\documentclass[11pt,oneside]{amsart}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\DeclareTextSymbolDefault{\textsection}{OMS}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{array,enumitem}
\usepackage[svgnames]{xcolor}
\usepackage{xurl}
\usepackage[unicode,colorlinks,allcolors=Navy,breaklinks=true,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\usepackage{bookmark}
\usepackage{orcidlink}
\hypersetup{pdftitle={An elementary proof of the linear MDS conjecture},
 pdfauthor={Xiang Fan},
 pdfsubject={Linear MDS codes over finite fields},
 pdfkeywords={MDS conjecture, arcs in finite projective spaces, inclusion operators, truncated polynomial rings, polynomial interpolation}}
\setlist{topsep=.45em,itemsep=.25em,parsep=.15em}
\setlist[enumerate,1]{leftmargin=2.1em,label=\textup{(\roman*)},ref=\roman*}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\allowdisplaybreaks[2]
\title[An elementary proof of the linear MDS conjecture]{An elementary proof of the linear MDS conjecture}
\author[Xiang Fan]{Xiang Fan\,{\protect\normalsize\orcidlink{0000-0003-2141-6657}}}
\address{School of Mathematics, Sun Yat-sen University, Guangzhou 510275, China}
\email{\href{mailto:fanx8@mail.sysu.edu.cn}{fanx8@mail.sysu.edu.cn}}
\subjclass[2020]{Primary 94B05; Secondary 51E21, 94B65}
\date{}
\keywords{MDS conjecture, arcs in finite projective spaces, inclusion operators, truncated polynomial rings, polynomial interpolation}
\begin{document}
\raggedbottom
\begin{abstract}
We give a self-contained elementary presentation of Chen, Huang, Wu and Zhang's proof of the linear maximum distance separable (MDS) conjecture. For every prime power $q$ and $2\leqslant k\leqslant q$, the maximum length of a $k$-dimensional linear MDS code over $\mathbb F_q$ is $q+1$, except that it is $q+2$ when $q$ is even and $k\in\{3,q-1\}$. Kernel and image identities for polynomial arrays reduce the upper-bound problem to characteristics two and three. Matrix interpolation and coefficient recovery settle these cases, respectively. This proof requires only basic linear algebra, finite fields, polynomial rings, ideals and quotient rings, and invokes no results from the cited literature.
\end{abstract}
\maketitle

\tableofcontents

\section{Introduction}
For a prime power $q$, let $\mathbb F_q$ denote the field with $q$ elements. A linear $[n,k]$ code over $\mathbb F_q$ is a $k$-dimensional subspace of $\mathbb F_q^n$; its length is $n$. It is \emph{maximum distance separable} (MDS) if the least number of nonzero coordinates in a nonzero element of the code is $n-k+1$.

The linear MDS conjecture goes back to Segre's question on arcs in finite projective spaces over fields of odd order \cite[p.~359, Problem I]{Segre}. In projective dimension $k-1$, points are the one-dimensional subspaces of $\mathbb F_q^k$. An \emph{arc} consists of at least $k$ such points with any $k$ spanning $\mathbb F_q^k$; see Ball and Lavrauw \cite[Sections 1--2]{BallLavrauw} for definitions and a survey. For $2\leqslant k\leqslant q$, the expected maximum is $q+1$, with the two classical exceptions in even characteristic stated below.

Ball \cite[Theorem 1.7]{Ball} proved the conjecture for $k\leqslant p$ in odd characteristic $p$, thereby settling the prime-field case. Ball and De Beule \cite[Theorem 5.2]{BallDeBeule} extended the range to $k\leqslant 2p-2$ over proper extension fields of odd characteristic. Chowdhury \cite[Definition~1.3 and Conjecture~1.9]{Chowdhury} formulated a full-row-rank conjecture for determinant-weighted inclusion matrices associated with arcs, and Ball and Chowdhury subsequently formulated a column-space conjecture \cite[Conjecture~1.6]{Ball18}.

In our earlier work \cite[Theorems 1.1 and 4.4]{Fan} (version of October 6, 2026), we proved the conjecture in odd characteristic $p$ for $2\leqslant k\leqslant q$ satisfying
\[
\min\{k,q+2-k\}\leqslant\left\lfloor\frac{(p-2)q+6p-10}{2p-3}\right\rfloor.
\]
This establishes unconditionally the dimension bound deduced from that conjecture in Ball \cite[Conjecture~1.6 and the following paragraph]{Ball18}. For fixed odd $p$, the general range grows linearly in $q$ rather than on the square-root scale, covering asymptotically a proportion $1-1/(2p-3)$ of all dimensions. The determinant-relation theorem settles Chowdhury's full-row-rank conjecture without the field-size restriction and gives a more general rank criterion over arbitrary fields of positive characteristic \cite[Theorem~4.4 and Corollary~4.5]{Fan}. For odd $q$, we also proved that normal rational curves in projective dimensions $2$ through $q-2$ are complete (cannot be enlarged as arcs) and that projective Reed--Solomon codes of length $q+1$ and dimension $2\leqslant k\leqslant q-2$ have covering radius $q-k$ \cite[Corollaries~1.2 and~1.3, and Section~6]{Fan}. The covering radius is the maximum, over all ambient vectors, of the minimum number of coordinates in which a vector differs from a codeword.

In October 2026, Kumar \cite[Theorem~1.1 and Section~8.3]{Kumar} released a proof report and Lean formalization for even characteristic. Chen and Huang \cite[Theorem~1.1]{CH} independently presented a proof of the same case on October 20; their preprint was subsequently revised with Zhang as a coauthor \cite[Theorem~1.2]{CHZeven}. On December 13, Chen, Huang and Zhang \cite[Theorem~1.1]{CHZfive} announced a proof in every characteristic $p\geqslant5$. Thus characteristic three was the remaining characteristic to be settled in general. For $p=3$, our earlier bound \cite{Fan} covers $\min\{k,q+2-k\}\leqslant q/3+2$. On December 27, Chen, Huang, Wu and Zhang announced a proof for all odd characteristics (\href{https://arxiv.org/abs/2612.43509v1}{arXiv:2612.43509v1}). Their second version, dated December 29, gives a proof in all characteristics \cite[Theorem~1.1]{CHWZ} and is the basis of this note. They explicitly note \cite[p.~2]{CHWZ} that their proof shares a feature with our earlier proof \cite[Sections~2 and~3.3]{Fan}: the alternating use of the first and $(p-1)$-st powers of an inclusion map (a sum over subsets).

Our elementary presentation of their argument \cite{CHWZ} proves the following theorem.
\begin{theorem}\label{thm:main}
Let $q$ be a prime power and $2\leqslant k\leqslant q$. The maximum length of a linear MDS code of dimension $k$ over $\mathbb F_q$ is
\[
\begin{cases}
q+2,&q\text{ even and }k\in\{3,q-1\},\\
q+1,&\text{otherwise}.
\end{cases}
\]
\end{theorem}

We retain the main strategy of Chen, Huang, Wu and Zhang \cite{CHWZ}, while reorganizing several of its algebraic steps. Section~\ref{sec:reduction} constructs codes attaining the bounds and reduces the upper bounds to excluding arcs of length $q+2$ in the remaining dimensions. Section~\ref{sec:tools} establishes the needed kernel and image identities by monomial decomposition and by direct induction and linear splitting in truncated polynomial rings. Section~\ref{sec:affine} uses ordinary polynomial division to construct the affine functionals and derives the characteristic bound. Section~\ref{sec:weighted} treats positive and zero degrees in a single weighted deletion lemma and obtains the polynomial relations for both small characteristics from a single array with coefficients indexed by triples. Section~\ref{sec:three} treats characteristic three by coefficient extraction and recovery, performing the backward corrections simultaneously at each stage of the restriction process. Section~\ref{sec:two} treats characteristic two by interpolating a homogeneous polynomial matrix directly in three variables, rather than first constructing interpolants in two variables and extending them one plane at a time. The required four-row identities are written and proved directly in matrix form.

We claim no priority for the complete proof of the linear MDS conjecture itself and credit Chen, Huang, Wu and Zhang for their breakthrough idea. Our aim is to give a self-contained elementary presentation of their proof strategy, requiring only basic linear algebra, finite fields, polynomial rings, ideals and quotient rings. All additional tools are developed in this note, without invoking any results from the cited literature; in particular, no prior knowledge of homological algebra, exterior algebra or Pfaffians is required.

\section{Reduction to arcs}\label{sec:reduction}
A linear $[n,k]$ code is the row space of a $k\times n$ matrix $G$ of rank $k$. The MDS condition is equivalent to linear independence of every $k$ columns: a nonzero linear combination of the rows has at least $k$ zero coordinates if and only if some $k$ columns are annihilated by a nonzero row vector. A system of $k-1$ homogeneous linear equations in $k$ row coefficients has a nonzero solution, so some nonzero row combination annihilates any prescribed $k-1$ columns. We call a family of $n\geqslant k$ columns in $\mathbb F_q^k$ an \emph{arc of rank $k$} if every $k$ columns are independent. Then every subfamily of at most $k$ columns is independent. For $k\geqslant2$, the columns represent distinct projective points, forming an arc in the sense of the introduction, and conversely any choice of nonzero representatives of such an arc gives an arc of rank $k$.

If the columns of $G$ form an arc of rank $k$ and $n>k$, let $G'$ be an $(n-k)\times n$ matrix whose rows form a basis of the orthogonal complement of the row space of $G$, with respect to the usual dot product. The columns of $G'$ form an arc of rank $n-k$: if $n-k$ of its columns were dependent, a nonzero row vector annihilating those columns would give a nonzero linear combination of the rows of $G'$, since $G'$ has full row rank. Its transpose would belong to $\ker G$ and be supported on at most $k$ coordinates, contrary to the independence of the corresponding columns of $G$. We call the columns of $G'$ the \emph{dual columns}. Deleting columns while retaining at least $k$ preserves the arc property.

Write $\mathsf T$ in a superscript for transpose. The $q+1$ columns $(1,t,\ldots,t^{k-1})^{\mathsf T}$ ($t\in\mathbb F_q$) and $(0,\ldots,0,1)^{\mathsf T}$ form an arc of rank $k$ by the Vandermonde determinant. In characteristic two and dimension three, one may add $(0,1,0)^{\mathsf T}$: the determinant with two finite-parameter columns is, up to sign, $(t-u)^2$, and the determinant with the last column and one finite-parameter column is nonzero. Duality gives the other exceptional dimension. Deleting columns yields all smaller lengths down to $k$.

In dimension two, the nonzero vectors split into $(q^2-1)/(q-1)=q+1$ one-dimensional subspaces, and distinct columns of an arc belong to distinct such subspaces. In dimension three, regard the one-dimensional subspaces as points and the two-dimensional subspaces as lines. The lines through an arc point correspond to the one-dimensional subspaces of the quotient by that point; there are $q+1$ of them. Each contains at most one other arc point, so the length is at most $q+2$. At equality every line through an arc point contains exactly one other arc point; hence any line meeting the arc contains exactly two arc points. There is a point outside the arc, since the plane has $(q^3-1)/(q-1)=q^2+q+1>q+2$ points. The lines through this point partition the arc into pairs, so $q$ is even.

By deletion, a violation of a nonexceptional upper bound gives an arc of length $q+2$. Its dimension $k$ and dual dimension $q+2-k$ are at least two. The preceding low-dimensional bounds exclude it if either is two, or if either is three and $q$ is odd. If $q$ is even and either is three, then $k\in\{3,q-1\}$, which is excluded by our assumption that the bound is nonexceptional. Passing to the dual if necessary, it therefore suffices to exclude arcs of length $q+2$ with $4\leqslant k\leqslant q+2-k$.

This also gives the upper bound for the exceptional dimension $q-1$: if $q\geqslant8$, deleting columns from an arc of dimension $q-1$ and length at least $q+3$ would give an arc of length $q+3$. Its dual has dimension four, and deleting one more column gives an arc of length $q+2$, one of the cases to be excluded. The exceptional dimension three was already treated. For $q=4$ the two exceptional dimensions coincide, and for $q=2$ neither is in the range of the theorem.

For the rest of the proof suppose such an arc exists, and write $p$ for the characteristic. Put
\[
K:=\mathbb F_q,\quad m:=q/p,\quad \ell:=n-k,\qquad n=q+2,\quad 4\leqslant k\leqslant\ell.
\]
Thus $q=pm$, $n=k+\ell$, and $m$ is a power of $p$, possibly $1$. Index the columns $\boldsymbol v_i\in K^k$ and their duals $\boldsymbol w_i\in K^\ell$ by a finite totally ordered set $\Omega$ of size $n$. Write $v_{ji}$ and $w_{\nu i}$ for their respective coordinates, with $1\leqslant j\leqslant k$ and $1\leqslant\nu\leqslant\ell$. We use the arc property of both families and the identity $\sum_{i\in\Omega} \boldsymbol w_i\boldsymbol v_i^{\mathsf T}=0$, which follows from the orthogonality of the two row spaces. In a sum or product over an indexed family, an index without a specified range runs over the label set of that family; an empty product is $1$. We write $I\setminus\{i\}$ for deletion of a label $i$ from a set $I$. In Section~\ref{sec:affine} we show $p\leqslant3$ and $\ell\leqslant2m-1$. Section~\ref{sec:weighted} constructs polynomial relations shared by the two small characteristics. Sections~\ref{sec:three} and~\ref{sec:two} complete their respective cases. The characteristic-two argument skips Sections~\ref{sec:affine} and \ref{sec:three}.

\section{Elementary algebraic tools}\label{sec:tools}
The main algebraic task in the proof is to solve linear equations whose unknowns are polynomials of prescribed degrees. Two simple ideas will be useful: dividing by a variable in a monomial, and using a power of a sum of variables that vanishes in a quotient ring. We develop both directly, including the auxiliary notation needed to apply them.

Suppose every subfamily of size at most $d$ in a family of linear forms in $d$ variables is independent. Then restriction to the common kernel of $r<d$ forms preserves this property for the remaining forms in dimension $d-r$: a linear dependence among at most $d-r$ restricted forms would give a dependence among at most $d$ original forms. Extending the $r$ forms to a coordinate system shows that the quotient by them is a polynomial ring and that homogeneous representatives can be chosen.

The same restriction argument gives a useful interpolation basis. Let $d,r\geqslant1$ and let $L_i$ be a family of $d+r-1$ linear forms in $d$ variables, every $d$ of them independent. The products of $r$ distinct forms constitute a basis of the homogeneous degree $r$ space. Indeed, for each such product choose a nonzero vector in the common kernel of the complementary $d-1$ forms. By independence every factor of the product is nonzero there, whereas every other product vanishes. The products are therefore independent, and their number is $\binom{d+r-1}{r}$, the dimension of the space. Dividing each product by its value at the corresponding vector gives a basis with unit evaluation at its own vector and zero evaluation at the others.

Let $T$ be a finite totally ordered set and let $\mathcal R$ be a commutative coefficient ring with identity. For each subset $I\subseteq T$ introduce a formal basis symbol $e_I$. For an integer $t$, write
\[
\mathcal E_t(T;\mathcal R):=\bigoplus_{I\subseteq T,\ |I|=t}\mathcal R e_I.
\]
In other words, this is the set of formal sums $f=\sum_{|I|=t}f_Ie_I$ with coefficients $f_I\in\mathcal R$, added and multiplied by scalars componentwise. We call such a sum an \emph{alternating array of order $t$}. We abbreviate $\mathcal E_t(T;\mathcal R)$ to $\mathcal E_t$ when the label set and the coefficient ring are understood. We write $e_i:=e_{\{i\}}$ and identify $e_{\varnothing}$ with $1$, so an array of order zero is a scalar. The space is zero if $t<0$ or $t>|T|$. An array is supported on $J\subseteq T$ if $f_I=0$ whenever $I\not\subseteq J$.

For disjoint subsets $I,J$ define the \emph{alternating product} $e_I\wedge e_J$ by concatenating their increasing lists, sorting the resulting list, and multiplying $e_{I\cup J}$ by the sign of the sorting permutation. If $I\cap J\ne\varnothing$, define this product to be zero. Extend it bilinearly. In particular, if $i_1<\cdots<i_t$, then $e_I=e_{i_1}\wedge\cdots\wedge e_{i_t}$ for $I=\{i_1,\ldots,i_t\}$. When the subscripts of a coefficient are written as an ordered list rather than a set, its value is the coefficient with the corresponding alternating sign. This convention includes zero for repeated indices.

For $i\in T$ and a $t$-element subset $I\subseteq T$, put $j=|\{h\in I:h<i\}|$. Define $\mathcal R$-linear \emph{insertion} and \emph{deletion} maps $\varepsilon_i:\mathcal E_t\to\mathcal E_{t+1}$ and $\partial_i:\mathcal E_t\to\mathcal E_{t-1}$ by
\[
\varepsilon_i e_I:=\begin{cases}(-1)^j e_{I\cup\{i\}},&i\notin I,\\0,&i\in I,\end{cases}
\qquad
\partial_i e_I:=\begin{cases}(-1)^j e_{I\setminus\{i\}},&i\in I,\\0,&i\notin I.\end{cases}
\]
Thus insertion is multiplication on the left by $e_i$, and deletion is zero on scalars. Write $\delta_{ij}$ for $1$ if $i=j$, and $0$ otherwise, and let $\operatorname{id}$ denote the identity map (also written $1$ in operator identities). Directly from the sign rules,
\begin{equation}\label{eq:sign}
\partial_i\partial_j+\partial_j\partial_i=\varepsilon_i\varepsilon_j+\varepsilon_j\varepsilon_i=0,\qquad
\partial_i\varepsilon_j+\varepsilon_j\partial_i=\delta_{ij}\operatorname{id}.
\end{equation}
In addition $\partial_i^2=\varepsilon_i^2=0$, also in characteristic two. A change of basis in the space of arrays of order one acts on higher arrays by expanding alternating products; the coefficient of $e_I$ in the product of $t$ columns is the determinant of the submatrix on the rows indexed by $I$. Applying the inverse change of basis proves invertibility. For coefficients $d_i\in\mathcal R$, let $D:=\sum_i d_i\partial_i$. For arrays $f,g$, with $f$ of order $t$, the sign rules give $D(f\wedge g)=(Df)\wedge g+(-1)^t f\wedge Dg$. In particular, the values of $D$ on a basis of $\mathcal E_1$ determine the deletion map in the corresponding array coordinates. These observations justify all changes of array coordinates below.

For polynomial variables $z_1,\ldots,z_r$ and a tuple $a=(a_1,\ldots,a_r)$ of nonnegative integers, write $z^a:=\prod_i z_i^{a_i}$. For a subset $S$ of variable labels put $z_S:=\prod_{i\in S}z_i$. The notation $\mathbf 1_{i\in I}$ is $1$ when $i\in I$ and $0$ otherwise. For a polynomial ring $K[z]=K[z_1,\ldots,z_r]$, write $K[z]_d$ for its homogeneous part of degree $d$, including zero; the same convention applies to a homogeneous quotient ring. We use $\deg_z$ for degree in the indicated group of variables. For an array, prescribed homogeneous degrees mean that each coefficient belongs to the specified homogeneous space. Negative homogeneous degrees and nonexistent array spaces always mean the zero space. Independent coefficient variables may be carried along without changing a specified degree in another group.

If a polynomial is divisible by prescribed powers of pairwise nonproportional nonzero linear forms, it is divisible by the product of those powers: the quotient by each form is a domain in which the others are nonzero, so the powers can be extracted successively.

Here is a simple example of the equation we shall repeatedly solve. Over $K[z_1,z_2]$, with labels $1,2$, take $D=z_1\partial_1+z_2\partial_2$. If $D(ae_1+be_2)=0$, then $z_1a+z_2b=0$. Since $z_1$ divides $b$, we can write $b=z_1c$ and $a=-z_2c$. Thus
\[
ae_1+be_2=c(z_1e_2-z_2e_1)=D(ce_{\{1,2\}}).
\]
In contrast, in the ring $K[z]/(z^2)$ with just one label, $D=z\partial_1$ kills $ze_1$, which is nonzero but cannot be the image of an order-two array. The following lemma generalizes these calculations: it describes both how to find preimages and which monomials can prevent a preimage from existing.

\begin{lemma}\label{lem:monomial}
Let $D:=\sum_{i=1}^r z_i^{d_i}\partial_i$ act on alternating arrays with labels containing $1,\ldots,r$, where the $d_i$ are positive integers. Each $z_i$ is an ordinary polynomial variable or is subject to $z_i^{c_i+1}=0$ for a nonnegative integer $c_i$; in the latter case take $d_i=1$. Additional independent variables and labels are allowed. Work over the resulting polynomial ring or quotient, on the direct sum of all array orders, so $D^2=0$. The quotient $\ker D/\operatorname{im}D$ has a basis represented by monomials with the following properties at each $i\leqslant r$: for ordinary $z_i$, the exponent is less than $d_i$ and $i$ is absent; for truncated $z_i$, either the exponent is zero and $i$ is absent, or the exponent is $c_i$ and $i$ is present.

For ordinary variables and $E:=\sum_{i=1}^r z_i^d\varepsilon_i$ ($d$ a positive integer), every $E$-annihilated array of order less than $r$ belongs to $\operatorname{im} E$. For either operator, a homogeneous element in the image has a homogeneous preimage of the required degree whenever all weights have the same degree in the variables under consideration.
\end{lemma}
\begin{proof}
Group the monomials $z^a e_I$ by the integers $a_i+d_i\mathbf1_{i\in I}$ ($1\leqslant i\leqslant r$), fixing the extra monomial factors and labels. The span of each group will be called a \emph{block}. The map $D$ preserves the blocks. For each label $i$, either both choices (present with exponent smaller by $d_i$, or absent) are possible, or just one is possible. On each block where both choices are possible for some label, fix such a label $i$. The reverse map $\mathcal H$ divides a monomial without $i$ by $z_i^{d_i}$ and inserts $i$ with its sign; it sends monomials containing $i$ to zero. By \eqref{eq:sign}, $D\mathcal H+\mathcal H D=1$ on this block: the $i$-term gives the identity, and the other terms cancel. On the remaining blocks set $\mathcal H=0$ and let $P$ project onto their span. Thus $D\mathcal H+\mathcal H D=1-P$ and $DP=PD=0$. If $Dg=0$, then $g=D\mathcal H g+Pg$. The listed monomials form a basis of $\operatorname{im}P$, and their classes are independent since $PD=0$.

For $E$, interchange present and absent in this argument, using blocks with fixed $a_i+d\mathbf1_{i\notin I}$. The reverse map divides by $z_i^d$ and deletes a present $i$ with its sign, giving $E\mathcal H+\mathcal H E=1$ on every block admitting both choices at some label. A remaining block must contain all $r$ labels. The stated homogeneous preimages follow from the divisions in the reverse maps (or by taking the appropriate homogeneous component).
\end{proof}

A useful consequence of the lemma is the following. If $X_i$ are linear forms in $R$ variables and every $R$ of them is independent (with at least $R$ labels), define $\alpha:=\sum_i X_i^{p-1}\varepsilon_i$, acting on arrays whose labels are those of the forms. It raises the order by one and the degree in these variables by $p-1$. Then
\begin{equation}\label{eq:alphaexact}
\ker(\alpha:\mathcal E_t\to\mathcal E_{t+1})=\alpha\mathcal E_{t-1}\quad(t<R).
\end{equation}
For negative orders both sides are zero. Otherwise choose $R$ of the forms $X_i$ as coordinate variables. The labels of these chosen forms distinguish a set of $R$ array positions. For each fixed set of outside labels of minimum size, the terms are killed by insertion on the chosen $R$ labels, since insertion of an outside label increases that size. Apply the second part of Lemma~\ref{lem:monomial} to obtain a preimage in those $R$ labels. Subtract its full $\alpha$-image. This raises the minimum number of outside labels; repeat until nothing remains. This proof preserves all independent coefficient variables and homogeneous degrees.

A different equation arises when the operator multiplies by a sum of variables rather than deleting an array index. If each variable has $p$-th power zero, so does their sum. Thus the image of its $(p-t)$-th power lies in the kernel of its $t$-th power. The next lemma specifies the degrees in which the reverse inclusion holds. This will allow us to solve successive equations even when multiplication by the sum itself has a nonzero kernel.

\begin{lemma}\label{lem:truncated}
Let $A:=K[Z_1,\ldots,Z_N]/(Z_i^{c_i+1}:1\leqslant i\leqslant N)$, where $0\leqslant c_i<p$, let $c:=\sum_i c_i$, and put $L:=\sum_i Z_i$. Write $A_a$ for the degree $a$ part. For $1\leqslant t<p$,
\begin{equation}\label{eq:exact}
\ker(L^t:A_a\longrightarrow A_{a+t})=L^{p-t} A_{a-p+t}
\end{equation}
if $2a+t\leqslant c$ or $2a\geqslant c+p-t$. If some $c_i=p-1$, the equality holds in every degree.
\end{lemma}
\begin{proof}
In characteristic $p$, the binomial theorem gives $(a+b)^p=a^p+b^p$ for commuting elements (the Frobenius identity). Hence $L^p=0$, so the reverse inclusion is automatic. We prove the two degree ranges by induction on $c$. For exponents $t=0,p$ the kernel and image identity holds in every degree, since $L^p=0$. When $c=0$, the ring is $K$, and neither degree condition holds at its only nonzero degree $a=0$ for $1\leqslant t<p$.

For $c>0$, choose a variable $Z_i$ with $c_i>0$. Write $Z=Z_i$ and $b=c_i$. Let $A'$ be obtained by reducing the exponent bound $b$ of $Z$ to $b-1$, and put $B=A'[z]/(z^2)$, with $z$ a new variable. Write $d$ for the sum of the original variables in $A'$. First we prove the identity for multiplication by $d+z$ on $B$. For $f=f_0+zf_1$ of degree $a$, with $f_0,f_1\in A'$ of degrees $a,a-1$ respectively, we have
\[
(d+z)^tf=d^tf_0+z(t d^{t-1}f_0+d^tf_1).
\]
Set $C=f_0+df_1/t$. The equation $(d+z)^tf=0$ is equivalent to $d^{t-1}C=d^{t+1}f_1=0$. For the two triples $(c-1,a,t-1)$ and $(c-1,a-1,t+1)$, the quantity $2a+t-c$ is unchanged. Both degree conditions, namely $2a+t-c\leqslant0$ or $2a+t-c\geqslant p$, therefore pass to the smaller ring. Induction, including the boundary exponents, gives homogeneous elements $C_0,F_1\in A'$ of degrees $a-p+t-1,a-p+t$ such that
\[
C=d^{p-t+1}C_0,\qquad f_1=d^{p-t-1}F_1.
\]
Using $z^2=0$ and $p-t=-t$ in $K$, we obtain
\[
(d+z)^{p-t}\big((d+tz)C_0-F_1/t\big)=d^{p-t+1}C_0-d^{p-t}F_1/t+zd^{p-t-1}F_1=f.
\]

We transfer this identity from $B$ to $A$. The map $\iota:A\to B$ sending $Z$ to $Z+z$ and leaving the other variables fixed is well defined, since $(Z+z)^{b+1}=0$. Define a linear map $P:B\to A$, leaving other monomial factors unchanged, by
\[
P(Z^j)=\frac{b-j}{b}Z^j,\qquad P(Z^jz)=\frac{1}{b}Z^{j+1}\qquad(0\leqslant j<b).
\]
Here $1\leqslant b<p$. Expanding $(Z+z)^j$ shows $P\iota=1$, including $j=b$. The displayed formulas give $P((Z+z)g)=ZP(g)$ on both types of monomials, also when $j=b-1$. Thus $P((d+z)g)=LP(g)$ and $\iota(Lg)=(d+z)\iota(g)$. For $L^tf=0$ apply the identity in $B$ to $\iota(f)$ and then apply $P$. Both maps preserve degrees, which proves \eqref{eq:exact}.

If some $c_i=p-1$, replace $Z_i$ by $L$ while retaining the other variables. The relation $Z_i^p=0$ becomes $L^p=0$ by the Frobenius identity. Thus $1,L,\ldots,L^{p-1}$ are a basis over the ring of the remaining variables, and \eqref{eq:exact} is immediate in each degree.
\end{proof}

\begin{remark}
The interpolation basis constructed above uses the same elementary construction as the homogeneous interpolation formula over $\mathbb R$ of Calvi and Phung \cite[Lemma~4.4 and (4.10)]{CalviPhung}, related to the natural lattices of Chung and Yao \cite[Section~3, Theorem~3]{ChungYao}. Lemma~\ref{lem:monomial} gives an explicit monomial calculation for the classical Koszul operators; for their standard definition see the Stacks Project \cite[Tag~0621]{Stacks}. The high-degree condition and the last assertion of Lemma~\ref{lem:truncated} are in Chen, Huang, Wu and Zhang \cite[Lemma~3.2]{CHWZ}. Both degree conditions and the saturated case of Lemma~\ref{lem:truncated} also follow from Mnukhin and Siemons \cite[Lemma~5.2 and Theorem~5.3]{MnukhinSiemons}: realize $Z_i^j$ as $j!$ times the sum of the square-free monomials of degree $j$ in a group of $c_i$ variables whose squares are zero. Multiplication by $L$ then corresponds to inclusion on the subspace fixed by the product of the permutation groups, whose order is prime to $p$.
\end{remark}

\section{Affine polynomial relations and the characteristic bound}\label{sec:affine}
Put $s:=k-2$, $b:=\ell+1$, and $e:=b-s$. Then $b+s=q+1$, $q+e=2b-1$, and $e\geqslant3$. We aim to distinguish one monomial from the sum of two spaces of polynomials: one arising from the affine linear equations and the other from a relation among deletions of arc labels. We construct a linear functional that vanishes on both spaces but not on the chosen monomial. Lemmas~\ref{lem:monomial} and~\ref{lem:truncated} will then show that the existence of this functional forces a bound on the characteristic and dimension.

We first construct polynomial functionals using ordinary division of polynomials in one variable. The choice $b=\ell+1$ leaves one free coordinate in the affine equations on $b$ dual columns, since any $\ell$ of them are independent. For $r$ additional columns we take a coefficient in $r$ additional free coordinates. This makes it possible to relate the functional on a set of labels to the functionals on the sets obtained by deleting one label.

\subsection{Polynomial division on an affine line}
For a polynomial $f$ and a monomial $M$ in specified variables, write $[M]f$ for the coefficient of $M$ in those variables, treating all other variables as coefficients. Thus $[t]$ extracts the coefficient of $t^1$. For polynomials $P(z),Q(z)$ over a commutative coefficient ring, with $Q$ monic of degree $d$, let $\operatorname{rem}_Q P$ be the unique remainder of degree less than $d$ in division of $P$ by $Q$. For fractions with such denominators, define $[z^{-1}]$ by
\[
[z^{-1}](P/Q):=[z^{d-1}]\operatorname{rem}_Q P
\]
(with value zero when $d=0$). A denominator with invertible leading coefficient is first made monic by dividing both numerator and denominator by that coefficient. Multiplying numerator and denominator by a monic polynomial $S$ replaces the remainder by $(\operatorname{rem}_QP)S$, so the specified coefficient is unchanged. Common denominators give linearity. The degree difference of $P/Q$ is $\deg P-\deg Q$ (with $\deg 0=-\infty$). Polynomials and fractions of degree difference at most $-2$ have value zero. For a fraction $G(\xi)$ of this kind, an invertible scalar $\lambda$ and a scalar $h$ in the coefficient ring, change the variable by $\xi=\lambda z+h$. Then
\begin{equation}\label{eq:scale}
[z^{-1}] G(\lambda z+h)=\lambda^{-1}[\xi^{-1}] G(\xi).
\end{equation}
This follows by changing variables in the remainder and the monic denominator. When the denominator's leading coefficient is a constant unit, the operation produces polynomials in the auxiliary parameters. It commutes with extracting the coefficient of degree one in any such parameter $t$. Indeed, in the coefficient ring modulo $t^2$, write a monic denominator as $Q_0+tQ_1$ and the numerator as $P_0+tP_1$. Here $Q_0$ is monic and $\deg_z Q_1<\deg_z Q_0$. In this ring the fraction equals
\[
\frac{P_0}{Q_0}+t\frac{P_1Q_0-P_0Q_1}{Q_0^2}.
\]
Using the common denominator $Q_0^2$, which is independent of $t$, proves that $[z^{-1}]$ commutes with this coefficient extraction. One may repeat the argument for several parameters. The division algorithm with monic denominators also commutes with specialization of the coefficient ring.

Suppose now that the denominator of $G(z)$ divides $\prod_i(z-a_i)^2$ over a field, with distinct $a_i$. For each $i$, after cancellation the expression $t^2G(a_i+t)$ has a denominator nonzero at $t=0$. Work modulo $t^2$, inverting this denominator in the quotient ring, and let $A_i$ and $B_i$ be its constant and linear coefficients in $t$, respectively. Subtract the fractions $A_i/(z-a_i)^2+B_i/(z-a_i)$ at each $a_i$. The remaining numerator is divisible by every $(z-a_i)^2$, hence by their product; the remainder is a polynomial. Thus
\begin{equation}\label{eq:partial}
[z^{-1}] G=\sum_i [t]t^2G(a_i+t).
\end{equation}
All these coefficients are computed in the quotient ring just described; the notation $[z^{-1}]$ requires no infinite expansion.

Let $\boldsymbol u:=(u_1,\ldots,u_\ell)^{\mathsf T}$ and $\boldsymbol y:=(y_1,\ldots,y_\ell)^{\mathsf T}$ be columns of independent variables. Write $K[u]$ and $K[y]$ for their respective coordinate polynomial rings, and let
\[
w_i(\boldsymbol u):=\boldsymbol w_i^{\mathsf T}\boldsymbol u\qquad(i\in\Omega).
\]
Thus $w_i$ is a linear polynomial, whereas $\boldsymbol w_i$ is its constant coefficient column. When $I\subseteq\Omega$ has size $b+r$ with $0\leqslant r\leqslant s+1$, introduce the variables $x_i$ for $i\in I$ and the products $x_D:=\prod_{i\in D}x_i$ for $D\subseteq I$. Consider the affine equations $\sum_{i\in I}x_i\boldsymbol w_i=\boldsymbol y$, i.e., the $\ell$ coordinate equations $\sum_{i\in I}x_iw_{\nu i}=y_\nu$. We construct $K[y]$-linear functionals $P_I(U)$, depending $K$-linearly on $U\in K[u]_r$, on the span over $K[y]$ of the residue classes of $x$-monomials of degree at most $b+1$ modulo the affine equations. When $U$ has coefficients in $K[y]$, the notation $P_I(U)$ denotes its $K[y]$-linear extension in this argument as well. The first property below concerns homogeneous polynomials in the $x$-variables with coefficients in $K$; the other properties extend by $K[y]$-linearity whenever the $x$-degrees are in range. The required properties are as follows. In the last identity $J\subseteq\Omega$ has size $b+r+1$, $0\leqslant r\leqslant s$, and $U\in K[u]_r$; the variables in $f$ are those indexed by $J$. The notation $f|_{x_i=0}$ means evaluation at zero in the indicated coordinate.
\begin{align}
P_I(U)(f)&\in K[y]_{\deg_x f-e-r}\quad(f\text{ homogeneous in }x),\label{eq:degreeP}\\
P_I(1)(x_D)&\ne0\quad (|I|=b,\ D\subseteq I,\ |D|=e),\label{eq:Pnonzero}\\
P_J(w_iU)(x_if)&=-P_{J\setminus\{i\}}(U)(\left.f\right|_{x_i=0})\quad (i\in J,\ \deg_x f\leqslant b).\label{eq:Pdelete}
\end{align}

For $L\subseteq I$ of size $r$, put $R=I\setminus L$. Number the labels in $R$ from $1$ to $b$ in their induced order. For $j\in R$ in position $h$, define $\gamma_j:=(-1)^{h+1}\det(\boldsymbol w_i:i\in R\setminus\{j\})$, where columns in a determinant are listed in the induced order. They are nonzero by the arc property, and expansion of a determinant with a repeated row gives $\sum_{j\in R}\gamma_j\boldsymbol w_j=0$. The matrix has rank $\ell$, so this vector spans its one-dimensional kernel. Introduce independent parameters $t_i$ and set $x_i=t_i$ for $i\in L$. Introduce one further indeterminate $z$ and choose a linear particular solution of the remaining affine equations (for instance, set one of the $x_j$ equal to zero and solve with the other $\ell$ columns). Add $\gamma_j z$ to its $j$-th coordinate for every $j\in R$. Define
\begin{equation}\label{eq:Pdef}
P_I\Bigl(\prod_{i\in L}w_i\Bigr)(f)
:=(-1)^r\Bigl[\prod_{i\in L}t_i\Bigr][z^{-1}]\frac{z^q f(x)}{\prod_{j\in R}x_j^2}.
\end{equation}
The power $z^q$ is chosen so that the formula is unaffected by a translation of $z$, and so that the numerator can have degree exactly one less than the denominator when $\deg_x f=e$.

First check independence of the particular solution. Two linear particular solutions differ by a multiple of the fixed kernel vector $(\gamma_j)_{j\in R}$, so changing the solution translates $z$ by a polynomial in the $y_\nu$ and $t_i$. Under this translation, $z^q$ changes by a term independent of $z$, by Frobenius. Its contribution to $[z^{-1}]$ is zero since the degree difference of $f/\prod_{j\in R}x_j^2$ is at most $1-b<-1$. A common sign change of the minors contributes $(-1)^{q+1}=1$. Thus the formula is independent of the particular solution and of that sign change; arbitrary rescaling of the minors is not being used. Substitution satisfies all the affine equations, so two representatives of the same class in the affine coordinate ring give equal values.

For homogeneous $f$ of degree $j$, the numerator and denominator in \eqref{eq:Pdef} have total degrees $q+j$ and $2b$ in $z,y_\nu,t_i$, respectively. Making the denominator monic in $z$ only divides by a nonzero constant. Each subtraction in polynomial division preserves the total degree of the remainder, so its coefficient of $z^{2b-1}$ is homogeneous of degree $q+j-2b+1=j-e$. Extracting the $r$ free-coordinate coefficients gives \eqref{eq:degreeP}. For $r=0$ and $f=x_D$ with $|D|=e$, the numerator has $z$-degree $q+e=2b-1$, so no division is needed. The same coefficient, after making the denominator monic, is $\prod_{i\in D}\gamma_i/\prod_{j\in I}\gamma_j^2\ne0$, giving \eqref{eq:Pnonzero}.

\emph{Linearity in the product argument.} Formula \eqref{eq:Pdef} assigns a value to each product of distinct linear forms. We must show that this value depends on the polynomial represented by the product, rather than on its presentation. For $r\geqslant1$ choose $\ell+r-1$ of the columns in $I$. By the interpolation basis in Section~\ref{sec:tools}, the $r$-fold products of the corresponding forms are a basis of $K[u]_r$.

It suffices to check relations that change one factor: any factor outside the chosen set can be expanded in the forms corresponding to $\ell$ chosen columns avoiding the other factors, reducing the number of outside factors until the product lies in the chosen basis.

Fix $A\subseteq I$ of size $r-1$ and put $J=I\setminus A$, of size $\ell+2$. The relation space of the columns in $J$ has dimension two. The relations with zero coordinate at any given label form a line, and these lines are distinct: a relation vanishing at two labels would be supported on $\ell$ independent columns. Fix one such label $j_0$. Take $(a_j)_{j\in J}$ to be the signed minors on $J\setminus\{j_0\}$, extended by $a_{j_0}=0$. All its other coordinates are nonzero. Choose another relation $(b_j)_{j\in J}$ with $b_{j_0}=1$.

For $i\ne j_0$, the vector with coordinates $a_i b_j-a_j b_i$ is a relation vanishing at $i$, and its coordinate at $j_0$ is $a_i$. The signed minors on $J\setminus\{i\}$ have coordinate at $j_0$ equal to $a_i$ up to sign, since both are signed determinants on $J\setminus\{i,j_0\}$. The one-dimensional relation space on $J\setminus\{i\}$ therefore identifies the whole direction vector with these minors up to a common sign, which has no effect on \eqref{eq:Pdef}. In particular, $a_i b_j-a_j b_i\ne0$ for distinct $i,j$.

Fix the common free coordinates $x_h=t_h$ for $h\in A$. The remaining affine equations have solutions of the form
\[
x_j=a_j\eta+b_j\xi+d_j\qquad(j\in J),
\]
where $\eta,\xi$ are independent parameters and each $d_j$ is linear in the $y$-variables and the $t_h$ ($h\in A$). For $i\ne j_0$, the equation $x_i=0$ gives $\eta=\eta_i:=-(b_i\xi+d_i)/a_i$. These roots are distinct over $K(y,(t_h)_{h\in A},\xi)$, since the determinants $a_i b_j-a_j b_i$ are nonzero for distinct labels. The factor $x_{j_0}=b_{j_0}\xi+d_{j_0}$ is independent of $\eta$ and nonzero in that field.

Put $H(\eta,\xi)=f(x)/\prod_{j\in J}x_j^2$ after this substitution, and define $R_i=[t]t^2H(\eta_i+t,\xi)$ for $i\ne j_0$. As a fraction in $\eta$, its denominator has degree $2b$ and its numerator has degree at most $b+1$. Hence \eqref{eq:partial} gives
\[
\sum_{i\ne j_0} R_i=[\eta^{-1}]H=0.
\]
To relate this identity to \eqref{eq:Pdef}, take the free coordinates $A\cup\{i\}$, with $i\ne j_0$, by setting $\eta=\eta_i+t_i/a_i$ and $\xi=a_i z$. Then $x_i=t_i$ and the coefficient of $z$ in $x_j$ for $j\ne i$ is precisely $a_i b_j-a_j b_i$. Before changing $\xi$, put $t=t_i/a_i$. Omitting $x_i^2$ from the denominator amounts to multiplying by $t_i^2=a_i^2t^2$; changing from $t$ to $t_i$ divides the first coefficient by $a_i$. Hence
\[
[t_i]t_i^2H(\eta_i+t_i/a_i,\xi)=a_i R_i.
\]
The remaining factors of the denominator in $t^2H(\eta_i+t,\xi)$ have nonzero constant leading coefficients in $\xi$, by the same determinant condition. Thus extraction of $[t_i]$ commutes with the weighted coefficient operation in \eqref{eq:Pdef}, and its value is polynomial in the other parameters. Changing $\xi=a_i z$ contributes $a_i^{-q-1}$ to this weighted coefficient by \eqref{eq:scale}. Since $a_i^q=a_i$, we obtain
\[
a_i P_I\Bigl(w_i\prod_{h\in A}w_h\Bigr)(f)=(-1)^r\Bigl[\prod_{h\in A}t_h\Bigr][\xi^{-1}](\xi^q R_i).
\]
Summing over $i\ne j_0$ gives the required relation by the vanishing sum of the $R_i$; the omitted term has coefficient $a_{j_0}=0$. Choosing two distinct coordinate-vanishing lines supplies a basis of the relation space, so this proves consistency for all relations.

Finally, for \eqref{eq:Pdelete} take $U=\prod_{i\in L}w_i$ with $L\subseteq J\setminus\{i\}$ of size $r$. On the left choose free coordinates $L\cup\{i\}$; the factor $x_i=t_i$ makes its first coefficient the evaluation at $t_i=0$, which is the right-hand construction except for the sign. By the basis argument the identity extends to all $U$. Pairing the affine equations with $\boldsymbol u$ gives $\sum_{i\in J}x_iw_i=\boldsymbol y^{\mathsf T}\boldsymbol u$. Summing \eqref{eq:Pdelete} therefore gives
\begin{equation}\label{eq:Pcompat}
\sum_{i\in J}P_{J\setminus\{i\}}(U)(\left.f\right|_{x_i=0})+P_J((\boldsymbol y^{\mathsf T}\boldsymbol u)U)(f)=0.
\end{equation}

\subsection{A nonzero functional and successive equations}
Keep the coordinate conventions of the preceding subsection. Work over the polynomial ring in independent variables $x_i,z_i$ ($i\in\Omega$) and $u_\nu,y_\nu$ ($1\leqslant\nu\leqslant\ell$), modulo the relations $z_i^2=z_ix_i=0$ and $y_\nu^p=0$. The variables $z_i$ record deleted labels: the relation $z_i^2=0$ prevents deleting a label twice, and $z_ix_i=0$ makes multiplication by $z_i$ set $x_i$ to zero. The relations $y_\nu^p=0$ allow us to retain a highest-degree coefficient in the $y$-variables and to use Lemma~\ref{lem:truncated}. Use arrays over this ring with label set $\{1,\ldots,\ell\}$, in contrast to the arc label set $\Omega$. Define the order-preserving multiplication operator $\theta$ and the order-lowering deletion operator $\partial$ by
\[
\theta:=\sum_{i\in\Omega} z_i+\sum_{\nu=1}^\ell u_\nu y_\nu,\qquad
\partial:=\sum_{\nu=1}^\ell \left(\sum_{i\in\Omega}x_i w_{\nu i}-y_\nu\right)\partial_\nu.
\]
The individual maps $\partial_\nu$ are the deletions defined in Section~\ref{sec:tools}, whereas $\partial$ is their indicated weighted sum. By Frobenius and the quotient relations, $\theta^p=0$. The deletion sign rules give $\partial^2=0$, and multiplication by $\theta$ commutes with $\partial$. Write $d:=(p-1)\ell$ and $\omega:=\prod_{\nu=1}^\ell y_\nu^{p-1}$. Consider a nonzero basis monomial $z_J U g(y) f(x)e_I$, with $J\subseteq\Omega$, $I\subseteq\{1,\ldots,\ell\}$ and $U,g,f$ monomials in the $u,y,x$-variables, respectively. Let $v=|I|$ and $r=\deg U$. At order zero we want to apply $P_{\Omega\setminus J}(U)$ to $f$. The number of surviving labels should then be $b+r$, so $|J|+r=n-b=s+1$. Moreover $P_{\Omega\setminus J}(U)(f)$ has $y$-degree $\deg_x f-e-r$ by \eqref{eq:degreeP}. Multiplying by $g(y)$ and extracting $[\omega]$ therefore calls for
\[
\deg_y g+\deg_x f-r=d+e.
\]
These requirements explain the two degree relations at order zero. To use the two operators at other orders, allow $a=|J|+r$ to vary and add the array order $v$ to the left side of the last relation. The latter sum is preserved by both operators: multiplication by $u_\nu y_\nu$ increases both $\deg_y g$ and $r$, and each term of $\partial$ increases polynomial degree by one while reducing order by one.

Write $h=r+d-\deg_y g$, so $h-r$ is the deficit in total $y$-degree. We impose $r\leqslant h\leqslant s$: the lower bound is automatic, and the upper bound ensures $\deg_x f=e+h-v\leqslant b$ throughout the construction. For integers $a,v$ let $M_a^v$ be the $K$-span of the basis monomials just described satisfying
\begin{equation}\label{eq:M}
|I|=v,\quad \deg U=r,\quad |J|=a-r,\quad
\deg g=d-h+r,\quad \deg f=e+h-v,\quad 0\leqslant r\leqslant h\leqslant s.
\end{equation}
The variables in $f$ avoid $J$ and every $y$-exponent is less than $p$. The preceding degree relations give $\theta:M_a^v\to M_{a+1}^v$ and $\partial:M_a^v\to M_a^{v-1}$: the $z$-part of $\theta$ increases $|J|$ by one, and its $uy$-part increases both $r$ and $\deg g$ by one. The $x$-part of $\partial$ increases $\deg f$ by one, while its $y$-part increases $\deg g$ by one and decreases $h$ by one. The only possible violation of $r\leqslant h\leqslant s$ would occur at $h=r$, when increasing $r$ or decreasing $h$ requires multiplication by a $y$-variable. This kills the monomial because its $y$-degree is already $d$. Thus the degree restrictions are compatible with all subsequent operations.

The weights of $\partial$ are the affine equations, while the two summands of $\theta$ correspond to the two terms in \eqref{eq:Pcompat}. Define a $K$-linear functional $\Lambda:M_{s+1}^0\to K$ on its monomial basis by
\[
\Lambda(z_J U g f):=[\omega]g(y)P_{\Omega\setminus J}(U)(f).
\]
It vanishes on $\partial M_{s+1}^1$: for a fixed $J,U$, deletion multiplies the coefficient by one of the coordinates of $\sum_{i\notin J}x_i\boldsymbol w_i-\boldsymbol y$, which vanishes on the affine space defining $P_{\Omega\setminus J}$. The input $x$-degree after multiplication is at most $e+s=b$. To check vanishing on $\theta M_s^0$, put $I=\Omega\setminus J$ for a monomial $z_J U g f$ in $M_s^0$. Then $|I|=b+r+1$, with $r=\deg U$. Multiplication by $z_i$ gives zero for $i\in J$, and otherwise removes $i$ from $I$ and sets $x_i=0$ in $f$. The term $\sum_\nu u_\nu y_\nu$ multiplies $U$ by $\boldsymbol y^{\mathsf T}\boldsymbol u$. Thus the value of $\Lambda$ on the product is
\[
[\omega]g(y)\left(\sum_{i\in I}P_{I\setminus\{i\}}(U)(f|_{x_i=0})+P_I((\boldsymbol y^{\mathsf T}\boldsymbol u)U)(f)\right)=0
\]
by \eqref{eq:Pcompat}. The coefficient of $\omega$ is unaffected by truncation: a discarded monomial has some $y$-exponent at least $p$ and cannot contribute to $\omega$. Choose $C\subseteq\Omega$ of size $s+1$ and $D\subseteq\Omega\setminus C$ of size $e$. The element $T_0=z_C x_D\omega$ belongs to $M_{s+1}^0$ with $r=h=0$, and $\Lambda(T_0)\ne0$ by \eqref{eq:Pnonzero}. Thus $T_0\notin\theta M_s^0+\partial M_{s+1}^1$.

To relate this nonzero value to the characteristic, start by trying to solve $\partial T_1=-\theta^{p-1}T_0$. Any such solution satisfies $\partial(\theta T_1)=-\theta^p T_0=0$, so the next equation to try is $\partial T_2=-\theta T_1$. This explains the alternating powers in the sequence below. We shall prove that if all the equations are solvable, then $T_0\in\theta M_s^0+\partial M_{s+1}^1$, contradicting its nonzero value under $\Lambda$. The first failure will instead give the dimension bound.

For each integer $v\geqslant0$, let $t_v$ be $1$ for even $v$ and $p-1$ for odd $v$. Define $a_0:=s+1$ and recursively $a_{v+1}:=a_v+t_{v+1}$. The identities $2a_0-t_0=2s+1=n-e$ and $t_v+t_{v+1}=p$ give the first equality below by induction. Applying it at $v+1$ and subtracting its value at zero gives $2(a_{v+1}-a_0)=p(v+1)+t_{v+1}-1$. Since $t_{v+1}\geqslant1$, we obtain
\begin{equation}\label{eq:a}
2a_v-t_v=n-e+pv,\qquad a_{v+1}-a_0\geqslant p(v+1)/2.
\end{equation}
\begin{lemma}\label{lem:descent}
Suppose that arrays $T_v\in M_{a_v}^v$ are given for $0\leqslant v\leqslant\ell$, with $T_{\ell+1}=0$, and
\[
\theta^{t_{v+1}}T_v+\partial T_{v+1}=0\quad(0\leqslant v\leqslant\ell).
\]
Then there exist $H_v\in M_{a_v-t_v}^v$, with $H_{\ell+1}=0$, such that $T_v=\theta^{t_v}H_v-\partial H_{v+1}$ for all $0\leqslant v\leqslant\ell$.
\end{lemma}
\begin{proof}
We prove the representation by successively removing groups of monomials. First we arrange the groups so that a correction never disturbs an earlier one. Then we solve the equations on each group, using the two lemmas of Section~\ref{sec:tools}.

Subtracting a family of the asserted form preserves the equations, since $\theta^p=\partial^2=0$ and the operators commute. Process the monomials in decreasing $h$, then increasing cardinality of the set $S\subseteq\Omega$ of labels of variables occurring with positive exponent in their $x$-part, treating each fixed $S$ separately. Multiplication by $\theta$ preserves $h,S$; the $y$-part of $\partial$ lowers $h$, and the $x$-part preserves or enlarges $S$. Hence a correction to the current component does not affect those already removed.

\emph{The ordinary-variable deletion map.} In the current component, divide each monomial by $x_S=\prod_{i\in S}x_i$. The part of $\partial$ preserving $S$ is the deletion $D$ given on the order-one coordinate symbols by $De_{\nu}=\sum_{i\in S}x_iw_{\nu i}$. If $|S|\leqslant\ell$, regard each $\boldsymbol w_i$ as the functional taking $e_\nu$ to $w_{\nu i}$, and complete the independent functionals for $i\in S$ to a basis of that dual space. Use the dual basis of order-one arrays, so the corresponding deletion weights are exactly the $x_i$ for $i\in S$, and zero on the remaining labels. The proof of Lemma~\ref{lem:monomial} gives the reverse map $\mathcal H$ (insertion after division) and the projection $P$ on the arrays after division by $x_S$ with $D\mathcal H+\mathcal H D=1-P$. Here $P$ retains only monomials of residual $x$-degree zero with none of the selected labels. Choose the paired coordinate in each group of residual $x$-monomials and array labels independently of the $z,u,y$-factors (for example, the least eligible coordinate). Both maps then commute with $\theta$: they change only the residual $x$-monomials and array labels, while the $z_i$-part of $\theta$ may add only an index outside $S$ and the $u_\nu y_\nu$-part acts on other variables. If $|S|>\ell$, the inequalities $|S|\leqslant e+h-v\leqslant e+s=b=\ell+1$ force $|S|=b$, $h=s$ and $v=0$. In this component all spaces of positive array order are zero, since the residual $x$-degree would be $-v$. Thus $D=0$ on the entire component and we may take $\mathcal H=0$, $P=1$. In particular, no independence of $b$ columns is needed here.

Within this component, write $T_v$ for the divided part of the original array. The equations are $\theta^{t_{v+1}}T_v+DT_{v+1}=0$. Applying $P$ gives $\theta^{t_{v+1}}PT_v=0$, since $PD=0$ and $P$ commutes with $\theta$. We seek $G_v$ in the range of $P$ with $\theta^{t_v}G_v=PT_v$, taking $G_v=0$ if $PT_v=0$. It remains to consider $v=e+h-|S|$, the only order at which $PT_v$ can be nonzero.

To apply the truncated multiplication lemma, notice that multiplication by $u_\nu y_\nu$ increases the two exponents together. Thus we can group the monomials by the integers $\beta_\nu=p-1-\deg_{y_\nu}g+\deg_{u_\nu}U$, where the two degrees here are the exponents in the monomials $g$ and $U$. They are nonnegative, preserved by $\theta$, and sum to $h$. For a fixed $\beta_\nu$, the possible exponents of $u_\nu$ form the interval from $\max(0,\beta_\nu-p+1)$ to $\beta_\nu$; the corresponding $y_\nu$-exponent is determined. For example, if $p=3$ and $\beta_\nu=1$, the two possible factors are $y_\nu$ and $u_\nu y_\nu^2$. Multiplication by $u_\nu y_\nu$ moves the first to the second and kills the second. In general, subtracting the lower endpoint of the interval from the $u_\nu$-exponent identifies this operation with multiplication by a variable of upper exponent $\min(\beta_\nu,p-1)$. The other terms of $\theta$ multiply by the $n-|S|$ square-zero variables. This is exactly the multiplication operator of Lemma~\ref{lem:truncated}. If some $\beta_\nu\geqslant p-1$, a variable has upper exponent $p-1$, so Lemma~\ref{lem:truncated} applies without a degree condition. Otherwise all lower endpoints are zero, the degree is $a_v$, and the sum of upper exponents is $n-|S|+h$. By \eqref{eq:a} and $v=e+h-|S|$,
\[
2a_v-t_v=n-|S|+h+(p-1)v\geqslant n-|S|+h.
\]
In the latter case this is the second degree condition of Lemma~\ref{lem:truncated} with $a=a_v$, $c=n-|S|+h$ and $t=t_{v+1}=p-t_v$. In either case the lemma gives the required $G_v$: multiplication acts only on the $z,u,y$-factors, so the array remains in the range of $P$ and $DG_v=0$. Restoring the exponent shifts and the corresponding $y$-exponents gives $x_SG_v\in M_{a_v-t_v}^v$ by \eqref{eq:M}.

Set $T_{-1}=0$, $G_{\ell+1}=0$ and $H_v=G_v-\mathcal H T_{v-1}$ in the divided component. Then $H_{\ell+1}=0$, since insertion on an order-$\ell$ array is zero. The reverse map $\mathcal H$ raises the array order by one and lowers the residual $x$-degree by one; since $a_v-t_v=a_{v-1}$ for $v\geqslant1$, the corrections have the prescribed degrees. Commuting $\mathcal H$ with $\theta$ and using the original equations, we obtain
\[
\theta^{t_v}H_v-DH_{v+1}=PT_v+\mathcal H DT_v+D\mathcal H T_v=T_v.
\]
Thus a single correction removes the whole component. Restore the factor $x_S$ in the corrections and use the full operators. Only later components can change, so the finite succession over $h,S$ gives the desired representation.
\end{proof}

\begin{proposition}\label{prop:bound}
The hypothetical arc satisfies $p\leqslant3$ and $m+1\leqslant\ell\leqslant2m-1$.
\end{proposition}
\begin{proof}
Starting with the element $T_0=z_Cx_D\omega$ chosen above, with $\Lambda(T_0)\ne0$, try successively to solve $\theta^{t_{v+1}}T_v+\partial T_{v+1}=0$ for $T_{v+1}\in M_{a_{v+1}}^{v+1}$, where $v=0,\ldots,\ell$ and $M_{a_{\ell+1}}^{\ell+1}=0$. At each step the element $\theta^{t_{v+1}}T_v$ is killed by $\partial$, because $t_v+t_{v+1}=p$ (and at $v=0$ the array order is zero). If every step succeeds, Lemma~\ref{lem:descent} gives $T_0=\theta H_0-\partial H_1$ with $H_0\in M_s^0$ and $H_1\in M_{s+1}^1$, contradicting $\Lambda(T_0)\ne0$. Thus some step fails, say at $0\leqslant v\leqslant\ell$.

We now use the failed equation to obtain numerical inequalities. The element in question is killed by deletion but has no deletion preimage of the required degrees. We shall determine the possible monomials representing this obstruction by Lemma~\ref{lem:monomial}.

Fix a monomial $z_JU$ in the $z,u$-variables whose coefficient array in $\theta^{t_{v+1}}T_v$ does not belong to the image of $\partial$ in the corresponding component. Such a component exists because $\partial$ preserves $z_J$ and $U$. Put $I=\Omega\setminus J$, $b'=|I|$, $r=\deg U$. If $v=0$, the element is $\theta^{p-1}T_0$; all terms containing $u_\nu y_\nu$ vanish because of $\omega$, so $r=0$ and $b'=b-p+1\leqslant\ell$ for a nonzero component. In this fixed component, at any array order $j$ of the deletion map (with the same $z_J,U$), the allowed degrees are governed by
\[
\deg_y\geqslant d-s+r,\qquad \deg_x+\deg_y+j=d+e+r,
\]
with $y_\nu^p=0$. Put $c=\min(b',\ell)$ and choose a basis of $K^\ell$ starting with $c$ independent columns from $I$. In this basis the first $c$ coordinates of $\sum_{i\in I}x_i\boldsymbol w_i$ are independent linear forms, and the other coordinates are zero. Complete these $c$ forms to a coordinate system in the $b'$ ordinary variables, and subtract the corresponding $y$-coordinate from each of the first $c$ forms. In the resulting coordinates the deletion weights are $c$ ordinary variables and $\ell-c$ truncated variables $-y_\nu$ ($c<\nu\leqslant\ell$). The array basis is the dual basis corresponding to the chosen basis of $K^\ell$, as in Lemma~\ref{lem:descent}. The change of $y$-basis preserves the relations $y_\nu^p=0$ by Frobenius. All substitutions, in both directions, preserve total degree and do not decrease the $y$-degree of any monomial. Hence the degree constraints above hold in the new coordinates.

We apply Lemma~\ref{lem:monomial} directly to these weights, choosing an ordinary coordinate whenever a block admits a pairing at one. The reverse map on such a block divides by an ordinary variable and inserts its label, preserving the lower bound on $y$-degree and the sum of polynomial degree and array order. In a block with no ordinary pairing, all ordinary variables used as weights have exponent zero and their labels are absent. If $b'>\ell$, all the array labels are among those used as ordinary weights, so an unpaired block can occur only at order zero. But the calculation for $v=0$ already gives $b'\leqslant\ell$. Hence the obstructing component must have $b'\leqslant\ell$. If $b'\leqslant\ell$, there are no other ordinary variables. In the blocks with no ordinary pairing the ordinary degree is zero. At array order $j$ the degree condition therefore gives
\[
\deg_y-(d-s+r)=e+s-j\geqslant0
\]
whenever the array space is nonzero, since $j\leqslant\ell$ and $e+s=\ell+1$. The reverse map at a truncated coordinate thus also preserves the degree constraints, including at order $v+1$. (The signs of the truncated weights may be absorbed into the corresponding $y$-variables.) Consequently the proof of Lemma~\ref{lem:monomial}, with this choice of reverse maps, works in the constrained spaces without modification. For $b'\leqslant\ell$, the remaining classes of order $v$ have a basis represented by
\[
y_1^{c_1}\cdots y_{b'}^{c_{b'}}\prod_{i\in H}y_i^{p-1}e_H,
\qquad H\subseteq\{b'+1,\ldots,\ell\},\quad |H|=v,
\]
where $0\leqslant c_i<p$ for $1\leqslant i\leqslant b'$ and $\sum_{i=1}^{b'} c_i=d+e+r-pv$. Since the chosen class is nonzero, such a monomial exists. In particular $v\leqslant\ell-b'$ and $0\leqslant d+e+r-pv\leqslant(p-1)b'$, whence
\[
v-e-r\geqslant(p-1)(\ell-b'-v)\geqslant0.
\]
As $p-1\geqslant1$ and $\ell-b'-v\geqslant0$, we have $v-e-r\geqslant\ell-b'-v$, or $a_{v+1}-a_0\leqslant1+2v-e$ by $b'=n-a_{v+1}+r$ and $a_0=k-1$. Together with \eqref{eq:a} this yields
\[
\frac{p(v+1)}2\leqslant1+2v-e.
\]
Thus $(4-p)v\geqslant2e+p-2>0$, so $p\leqslant3$. In particular $4-p>0$. Since $v\leqslant\ell$ and $e=2\ell-pm+1$, we obtain
\[
0\leqslant(4-p)\ell-2e-p+2=p(2m-1-\ell).
\] The lower bound follows from $\ell\geqslant(q+2)/2\geqslant m+1$.
\end{proof}

\begin{remark}
The polynomial functionals of this section reconstruct those of Chen, Huang, Wu and Zhang \cite[Section~2]{CHWZ} using finite coefficient operations and ordinary polynomial division.
\end{remark}

\section{Weighted polynomial relations}\label{sec:weighted}
We now need a version of the deletion argument with weights that are products of two linear forms. The two groups of variables will come from the two families of arc columns. Unlike the coordinate variables of Section~\ref{sec:tools}, the forms within a group may have linear relations. We use their independence on small label sets to reduce the problem by setting one form equal to zero at a time. For the next lemma, $T$ is a finite totally ordered label set, $N=|T|$, and $R,S$ are positive integers. Let $X_i$ ($i\in T$) be linear forms in $R$ variables and $B_i$ linear forms in a disjoint group of $S$ variables. Assume every subfamily of at most $R$ of the $X_i$ and at most $S$ of the $B_i$ is independent. Here the $X$-degree and the $B$-degree mean the total degrees in the respective groups of coordinate variables; the forms $X_i,B_i$ themselves need not be algebraically independent. On arrays with label set $T$ put $D_B:=\sum_{i\in T}X_iB_i\partial_i$. This lowers the order by one and raises each of the two degrees by one. We may allow additional independent polynomial variables as coefficients. By the coefficient matrix of a family of linear forms we mean the matrix whose columns are their coefficient vectors. We treat the positive-degree case together with explicit generators and a multiplier property for arrays independent of the $X$-variables, since division by a form may reduce a degree to zero.
\begin{lemma}\label{lem:weighted}
Suppose $t\geqslant1$ and $N\leqslant R+S+t-2$. Let $f$ be an array of order $t$ satisfying $D_B f=0$, homogeneous of degrees $a,b$ in the $X$- and $B$-variables, respectively.

For each $J\subseteq T$ with $|J|=R+t$, choose a basis of the kernel of the $X$-coefficient matrix on $J$ and let $c^J_I$ ($I\subseteq J$, $|I|=t$) be the minors on the rows indexed by $I$ of the matrix with these basis vectors as columns. If $a=0$, then $f$ is a polynomial combination, with coefficients independent of the $X$-variables, of the arrays $G^J$ of order $t$ defined by
\begin{equation}\label{eq:GJ}
G^J_I:=\begin{cases}c^J_I\prod_{j\in J\setminus I}B_j,& I\subseteq J,\\0,&\text{otherwise},\end{cases}
\quad |I|=t.
\end{equation} In particular, if $f\ne0$, then $b\geqslant R$. For every linear form $L$ in the $X$-variables, $Lf=D_B Q$ for an array $Q$ of order $t+1$ and degrees $0,b-1$.

If $a,b>0$, then $f=D_B Q$ for an array $Q$ of order $t+1$ and degrees $a-1,b-1$.
\end{lemma}
\begin{proof}
Fix a set $J$ of $R+t$ labels. For a constant array $c$ supported on $J$, multiply its component $c_I$ by $\prod_{j\in J\setminus I}B_j$ and apply $D_B$. The component indexed by $H$ is the component of $\sum_{i\in J}X_i\partial_i$ applied to the original array, multiplied by $\prod_{j\in J\setminus H}B_j$. In particular $D_BG^J=0$, since the constant array $c^J$ is the alternating product of kernel basis vectors. Given $L$, choose a constant array $d$ of order one on $J$ with $\sum_{i\in J}d_iX_i=L$. The same multiplication applied to $d\wedge c^J$ gives an array of degrees $0,R-1$ with image $LG^J$, by the deletion rule. Thus generation implies the asserted degree bound and multiplier property (take the homogeneous parts of the multipliers).

We first prove generation in the case $a=0$. We use the following elementary fact about $n_0$ linear forms $B_j$ in $S$ variables, every subfamily of at most $S$ independent. If $1\leqslant c\leqslant\min(n_0,S-1)$, the intersection of the ideals $(B_j:j\in A)$ over all $c$-element sets $A$ is generated by the products of $n_0-c+1$ distinct forms. Every such product belongs to every ideal. For the reverse inclusion, use induction on $n_0$: for $c=1$ extract all the pairwise nonproportional factors, and for $c=n_0$ there is only one ideal. Otherwise restrict to $B_{n_0}=0$ and apply induction with $c-1$ to the remaining forms. Subtract lifted multiples of products of $n_0-c+1$ of those forms; the difference is divisible by $B_{n_0}$. Its quotient still belongs to each ideal of $c$ of the remaining forms, because $B_{n_0}$ is nonzero in the polynomial ring modulo that ideal. Apply induction with $c$ to the quotient. Multiplication by $B_{n_0}$ gives the required products. The proof permits extra independent coefficient variables and preserves homogeneity.

Take the lexicographically greatest increasing $t$-tuple $I$ with $f_I\ne0$ (compare at the first differing label) and let $i=\min I$. In the coefficient of $e_{I\setminus\{i\}}$ in $D_Bf$, the terms with an additional label greater than $i$ vanish by the choice of $I$. Let $n_0$ be the number of labels less than $i$. If $n_0<R$, independence of the $X$-forms gives $B_if_I=0$, which is impossible. Otherwise set $c=n_0-R+1$. The label bound gives $c\leqslant S-1$. Set any $c$ of the earlier $B$-forms equal to zero. The remaining at most $R$ weights have independent $X$-forms, so $B_if_I$ vanishes there and hence so does $f_I$. The fact just proved expresses $f_I$ as a combination of products of $R$ earlier forms. For each such product, with label set $U$, the generator $G^{I\cup U}$ has $I$-coefficient a nonzero multiple of the product: projection of the constant kernel onto the coordinates in $I$ is invertible since the $R$ columns indexed by $U$ are independent. Every other nonzero component has an index set lexicographically smaller than $I$. Subtract the corresponding multiples and repeat. This proves generation, and therefore also the degree bound and multiplier property proved above.

For $a,b>0$, use induction on $N$ for all dimensions and orders. If $N=0$ or $t>N$ there is nothing to prove. For $t\geqslant2$, fix $i$. The array $\partial_i f$ on $T\setminus\{i\}$ is killed by $D_B$ and satisfies the induction bound for order $t-1$. Write $\partial_i f=D_Bg$ by induction. By \eqref{eq:sign}, $\partial_i(-D_B\varepsilon_i g)=D_Bg$. Subtract this image from $f$; the remainder has no component containing $i$, and induction on the remaining labels finishes the proof.

For order one the bound is $N\leqslant R+S-1$. Write $f_i=f_{\{i\}}$. If $R=1$, write $X_i=c_i x$ with $c_i\ne0$. The $B_i$ are independent, and after cancelling $x^{a+1}$ the array $f/x^a$ is killed by $\sum c_iB_i\partial_i$. Lemma~\ref{lem:monomial} expresses it as an image; multiply the preimage by $x^{a-1}$ to obtain a $D_B$-preimage of $f$. The case $S=1$ follows by exchanging groups.

Now suppose $R,S\geqslant2$. Fix $i$ and restrict to $B_i=0$. The independence property and the order-one label bound hold for the remaining labels by Section~\ref{sec:tools}. Lift the inductive preimage and subtract its $D_B$-image. We may assume $f_j=B_i g_j$ for $j\ne i$. Cancelling $B_i$ gives
\[
X_i f_i+\sum_{j\ne i}X_j B_j g_j=0.
\]
The array $g$ has degrees $a,b-1$. Restrict to $X_i=0$; the resulting array on the remaining labels is killed by the restricted operator and the induction bound holds. We lift it to an array $\widetilde g$ on those labels such that $B_i\widetilde g$ is a $D_B$-image. If $b>1$, lift the homogeneous preimage given by induction and take its $D_B$-image as $\widetilde g$. If $b=1$, use the generation assertion for degree zero in one group, with the groups exchanged. The constant relations of the generators involve only the unchanged $B$-forms, so restoring the original $X$-forms and lifting the multipliers gives an array $\widetilde g$ killed by $D_B$. The multiplier property on the remaining labels makes $B_i\widetilde g$ a $D_B$-image. Subtract $B_i\widetilde g$ from $f$. Now $f_j=X_iB_i h_j$ for $j\ne i$, with $h_j$ of degrees $a-1,b-1$, and the equation forces $f_i=-\sum_{j\ne i}X_jB_j h_j$. The remaining array is $D_B(\sum_{j\ne i}h_j\varepsilon_i e_j)$. This completes the induction, with all preimages in the prescribed degrees.
\end{proof}

\subsection{Relations furnished by the arc}
For the remainder we need only the cases $p=2,3$. Now use the arc label set $\Omega$. Let $\boldsymbol v$ and $\boldsymbol x$ be columns of $k$ and $\ell$ independent coordinate variables, respectively. Thus $\boldsymbol v$ is a variable column, whereas each $\boldsymbol v_i$ is a fixed arc column. These $\boldsymbol x$-variables are new coordinates, not the variables indexed by $\Omega$ in Section~\ref{sec:affine}. Put $V_i(\boldsymbol v):=\boldsymbol v_i^{\mathsf T}\boldsymbol v$ and $X_i(\boldsymbol x):=\sum_{\nu=1}^\ell w_{\nu i}^{m}x_\nu$ for $i\in\Omega$. The variable groups have dimensions $k$ and $\ell$, respectively, and their forms have the requisite independence, since taking $m$-th powers is a field automorphism of $K$. The orthogonality relation gives $\sum_i w_{\nu i}v_{ji}=0$ for every pair of coordinate positions. Since $m$ is a power of $p$, raising this equality to the $m$-th power gives $\sum_i w_{\nu i}^m v_{ji}^m=0$. Also $(w_{\nu i}^m)^p=w_{\nu i}$ since $pm=q$. Expanding the two sums below by coordinates therefore gives the formal polynomial identities
\begin{equation}\label{eq:Frob}
\sum_i X_i^pV_i=\sum_i X_iV_i^m=0.
\end{equation}
For each label $a\in\Omega$, put $E:=\Omega\setminus\{a\}$ and $\tau:=V_a$. On arrays with labels in $E$ let $\Delta:=\sum_{i\in E}X_i\partial_i$, which lowers the order by one and raises the $\boldsymbol x$-degree by one. We will construct arrays simultaneously for all labels $a$: for each $a$ there is an array $H_a$ of order two on $E$, of degrees $(p-2,m)$ in $(\boldsymbol x,\boldsymbol v)$, with components $(H_a)_{ij}$ divisible by $V_iV_j$ and satisfying
\begin{equation}\label{eq:H}
\Delta H_a=\tau^{m-1}\sum_{i\in E}X_i^{p-1}V_i e_i-X_a^{p-1}\sum_{i\in E}V_i^m e_i.
\end{equation}
On $\Omega$, put $D_V:=\sum_i X_iV_i\partial_i$. By \eqref{eq:Frob}, the arrays $\sum_i X_i^{p-1}e_i$ and $\sum_i V_i^{m-1}e_i$ are killed by $D_V$, as is their alternating product. Its degrees $p-1,m-1$ are positive ($q\geqslant6$ and $p\leqslant3$), and $|\Omega|=\ell+k$ satisfies the label bound of Lemma~\ref{lem:weighted} at order two. Thus a single array $U$ of order three and degrees $(p-2,m-2)$ satisfies
\[
D_VU=\Bigl(\sum_i X_i^{p-1}e_i\Bigr)\wedge\Bigl(\sum_i V_i^{m-1}e_i\Bigr).
\]
By the deletion rule and $D_V\partial_a=-\partial_a D_V$, the $i$-th component of $D_V\partial_aU$ is $\tau^{m-1}X_i^{p-1}-X_a^{p-1}V_i^{m-1}$. Set $(H_a)_{ij}=V_iV_j(\partial_a U)_{ij}$ for $i,j\in E$. Then the $i$-th component of $\Delta H_a$ is $V_i$ times that of $D_V\partial_aU$, giving \eqref{eq:H} for every $a$.

\begin{remark}
The positive-degree assertion of Lemma~\ref{lem:weighted} is due to Chen, Huang, Wu and Zhang \cite[Lemma~4.2]{CHWZ}. The intersection-of-ideals identity proved within that lemma also appears in their argument \cite[(4.4)]{CHWZ}; for properly intersecting projective hyperplanes the corresponding product-generation formula is in Geramita, Harbourne and Migliore \cite[Proposition~2.9(4)]{GHM}. The relations \eqref{eq:H} are established by Chen, Huang, Wu and Zhang \cite[Proposition~4.1]{CHWZ}; the construction here derives them for all labels from a common array of order three.
\end{remark}

\section{Characteristic three}\label{sec:three}
Let $p=3$. By Proposition~\ref{prop:bound}, $(3m+2)/2\leqslant\ell\leqslant2m-1$, so $m\geqslant4$. Since $m$ is a power of three, $m\geqslant9$. Set $D:=m-1$. Fix a label $a\in\Omega$ and retain $E,\tau,\Delta$ associated with it in the preceding subsection. Let $\boldsymbol y$ be a variable vector in the hyperplane $\ker\tau\subseteq K^k$, expressed using any fixed basis of that hyperplane, independently of $\boldsymbol x$ and $\boldsymbol v$. Thus the $\boldsymbol y$-variables number $k-1$, and $L_i(\boldsymbol y):=V_i(\boldsymbol y)$ ($i\in E$) denotes the restriction of the linear form. This $\boldsymbol y$ is unrelated to the variables in Section~\ref{sec:affine}. By the restriction observation in Section~\ref{sec:tools}, every subfamily of at most $k-1$ of the $L_i$ is independent. In this section all arrays have label set $E$ unless a smaller label set is specified; their coefficients are polynomials in the coordinates of $(\boldsymbol x,\boldsymbol y,\boldsymbol v)$. We write $K[\boldsymbol x,\boldsymbol y,\boldsymbol v]$ for this polynomial ring. Put
\[
A:=\sum_{i\in E}X_i^2 L_i\varepsilon_i.
\]
The map $A$ raises the order by one, the $\boldsymbol x$-degree by two and the $\boldsymbol y$-degree by one; $\Delta$ has the same meaning as before. When applied to a scalar, $A$ produces an array of order one. In particular $A(\tau^D)=\tau^D\sum_{i\in E}X_i^2L_i e_i$.
The sign rules \eqref{eq:sign} give $\Delta^2=A^2=0$ and $\Delta A+A\Delta=\sum_{i\in E}X_i^3L_i=0$ by \eqref{eq:Frob} on $\ker\tau$.

Let $\mathcal M_t\subseteq\mathcal E_t(E;K[\boldsymbol x,\boldsymbol y,\boldsymbol v])$ consist of arrays whose component $f_I$ belongs to the product of ideals $\prod_{i\in I}(L_i(\boldsymbol y),V_i(\boldsymbol v))$: equivalently, it is a polynomial combination of the products obtained by choosing one of $L_i(\boldsymbol y),V_i(\boldsymbol v)$ for every $i\in I$. In particular $\mathcal M_0=K[\boldsymbol x,\boldsymbol y,\boldsymbol v]$. Unless specified otherwise, a degree triple in this section lists the degrees in $(\boldsymbol x,\boldsymbol y,\boldsymbol v)$, in that order.
\subsection{Reduction to a hyperplane}
We begin with the relation \eqref{eq:H} furnished by the arc. With $z$ an independent scalar indeterminate, the array $F=[z]H_a(\boldsymbol x,\boldsymbol v+z\boldsymbol y)$ has degrees $(1,1,D)$ and is in $\mathcal M_2$ by the divisibility of the entries of $H_a$. Taking the first coefficient in \eqref{eq:H}, using $\tau(\boldsymbol y)=0$ and $(V_i(\boldsymbol v)+zL_i(\boldsymbol y))^m=V_i(\boldsymbol v)^m+z^mL_i(\boldsymbol y)^m$, gives $\Delta F=A\tau^D$.

It suffices to prove the following assertion: whenever $F^*\in\mathcal M_2$ has degrees $(1,1,D)$ and $\Delta AF^*=0$, its restriction to $\tau(\boldsymbol v)=0$ is the $\Delta$-image of an array of order three and degrees $(0,1,D)$ whose components belong to the corresponding products of ideals on the hyperplane. We explain first why this is sufficient.

Suppose the assertion holds. Fix a linear form $w(\boldsymbol v)$ independent of $\tau$. Starting with the array $F$ just constructed, we successively obtain arrays $F^*\in\mathcal M_2$ of degrees $(1,1,D)$ satisfying
\[
\Delta F^*=A(\tau^{D-r}w^r),\qquad 0\leqslant r\leqslant D.
\]
The initial array gives $r=0$. Since $\Delta AF^*=0$ by anticommutation and $A^2=0$, the assertion provides a preimage on $\tau(\boldsymbol v)=0$. Lift its homogeneous multipliers in the generating products to obtain $Q'\in\mathcal M_3$ of degrees $(0,1,D)$ such that $F^*-\Delta Q'$ is divisible by $\tau$. This difference belongs to $\mathcal M_2$, since deletion preserves the required factors at the remaining labels. Its quotient by $\tau$ also belongs to $\mathcal M_2$: in component $ij$, extend $V_i,V_j,\tau$ to a coordinate system in $\boldsymbol v$. The generators for that component do not involve the coordinate $\tau$, so division by $\tau$ preserves their ideal, by comparing coefficients of powers of $\tau$.

If $r<D$, replace $F^*$ by $w(F^*-\Delta Q')/\tau$. This has the same degrees and satisfies the displayed equation with $r+1$, because $\Delta^2=0$ and $\Delta,A$ commute with scalar multiplication by $w,\tau$. At $r=D$, the divisibility of $F^*-\Delta Q'$ implies that $Aw^D$ is divisible by $\tau$. But $A(1)$ is nonzero and independent of $\boldsymbol v$, and $w$ remains nonzero modulo $\tau$. This contradiction proves the sufficiency of the assertion.

\subsection{Restriction and lifting of coefficients}
The hyperplane assertion will be obtained from an equation after coefficient extraction. To keep the required factors when solving that equation, we use the generating products of the ideals defining $\mathcal M_t$ directly.

Write $(B_i,C_i)$ for either $(L_i,V_i)$ or $(V_i,L_i)$, with the same choice for every label. The $B$- and $C$-degrees refer to the respective groups of coordinate variables. Say that an array $f\in\mathcal M_t$ has at most $r$ missing $B$-factors if each component $f_I$ can be expressed as
\[
f_I=\sum_{J'\subseteq I,\ |J'|\leqslant r} h_{I,J'}\prod_{j\in J'}C_j\prod_{i\in I\setminus J'}B_i
\]
with polynomial coefficients $h_{I,J'}$. This condition concerns the existence of such a representation, not a count of the factors dividing the entire coefficient. A homogeneous array of $C$-degree $c$ satisfies it for $r=c$, by taking homogeneous multipliers. We use this description for $t\leqslant k-1$, so for each component index set $I$ the forms $B_i$ ($i\in I$) are independent. The bound $r<0$ means the zero array, and $r\geqslant t$ imposes no extra condition.

For an array $f$ with at most $r$ missing $B$-factors, fix $J\subseteq E$ of size $r$, where $0\leqslant r\leqslant t$. Write $|_{B_J=0}$ for restriction to the common kernel of the forms $B_j$ ($j\in J$), and use the same symbols for the remaining forms after restriction. For $H\subseteq E\setminus J$ of size $t-r$, let $f_{H,J}$ be the coefficient in the order $e_H\wedge e_J$, with its alternating sign. Set
\begin{equation}\label{eq:rho}
\rho_J(f)_H:=\frac{\left.f_{H,J}\right|_{B_J=0}}{\prod_{j\in J}C_j\prod_{i\in H}B_i}.
\end{equation}
In the displayed representation of $f_{H\cup J}$, only the term $J'=J$ can survive restriction to $B_J=0$. The denominator is nonzero in the restricted polynomial ring, so $\rho_J(f)_H$ is precisely its polynomial multiplier after restriction, with the indicated sign. For example, $C_i B_j f_0\,e_j\wedge e_i$ contributes $f_0|_{B_i=0}$ at $e_j$ when $J=\{i\}$. The order and degrees change as follows:
\[
\begin{array}{c|ccc}
\text{order}&X\text{-degree}&B\text{-degree}&C\text{-degree}\\ \hline
 t&a&b&c\\
 t-r&a&b-(t-r)&c-r
\end{array}
\]
If all the $\rho_J(f)$ vanish, each multiplier with $|J'|=r$ belongs to the ideal generated by the $B_j$ for $j\in J'$. Write it as a sum of multiples of these forms. In a summand containing $B_j$, replace the selected factor $C_j$ by $B_j$ and include $C_j$ in the multiplier instead. This reduces the bound to $r-1$, with homogeneous multipliers of the appropriate degrees. For $r=0$ the conclusion is $f=0$. Conversely, a bound $r-1$ gives zero restrictions. When $t<r$ set $\rho_J(f)=0$; the bound $r-1$ already holds.

To lift a prescribed value of $\rho_J$, choose homogeneous polynomial representatives of its coefficients and multiply each by the denominator of \eqref{eq:rho}, in the component ordered as $H,J$. Set all other components to zero. The lifted array has the required bound $r$, and its value at any other $r$-set $J'$ is zero: either the component does not contain $J'$, or a factor $B_i$ with $i\in J'\setminus J$ is set to zero. Thus the values at different $J$ can be lifted independently.

The restriction observation gives the independence property in $k-r$ variables if $B=V$, and in $k-1-r$ variables if $B=L$, provided these dimensions are positive. The number of remaining labels is $\ell+k-1-r$. Thus the label bound of Lemma~\ref{lem:weighted}, with the first dimension $\ell$, holds for every positive order if $B=V$, and for every order at least two if $B=L$. The $X$- and $C$-variables are unchanged.

Deletion $\Delta$ preserves the bound on missing factors: in each generating product the factor of the deleted label simply becomes part of the multiplier. When $B=L$, insertion by $A$ also preserves it, since the new label contributes its $L$-factor. On the restricted arrays with labels $E\setminus J$ define
\[
D_B:=\sum_{i\in E\setminus J}X_i(B_i|_{B_J=0})\partial_i,
\qquad \alpha:=\sum_{i\in E\setminus J}X_i^2\varepsilon_i.
\]
Here $D_B$ is the deletion operator of Section~\ref{sec:weighted} for the restricted forms, and $\alpha$ is the insertion operator in \eqref{eq:alphaexact} with $p=3$. The local identities, with the indicated condition on insertion, follow directly from \eqref{eq:rho}:
\begin{equation}\label{eq:local}
\rho_J(\Delta f)=D_B\rho_J(f),\qquad \rho_J(Af)=\alpha\rho_J(f)\quad\text{if }B=L.
\end{equation} Indeed a deleted label outside $J$ supplies one extra $B_i$ in the quotient; an inserted label in $J$ gives zero and an inserted label outside $J$ cancels the new denominator factor. The sign convention puts the labels of $J$ at the right, so the local signs are unchanged. These identities also apply at the endpoints. If the input has order $r-1$, the only way an inserted term can contain all labels of $J$ is by insertion of one of them; for $A$ with $B=L$ this introduces a factor $B_j$ and the term vanishes on restriction. Deletion from order $r$ has zero local value, on both sides, at order $-1$. Smaller orders give zero local values by convention.

The local equations below will end at $B$-degree zero. For $N=R+S$ and array order at least two, Lemma~\ref{lem:weighted}, with the variable groups exchanged, shows that a nonzero array killed by $D_B$ and independent of the $B$-variables must have $X$-degree at least $S$. We need one further statement for the case of equality, with the notation and independence assumptions of Section~\ref{sec:weighted}.

\begin{lemma}\label{lem:terminal}
In characteristic three, suppose $N=R+S$, $R\geqslant3$, $1\leqslant S\leqslant R-1$, and $\sum_i X_i^3B_i=0$. Let $f$ be an array of order $R-1$ and degrees $S,0$ in the $X$- and $B$-variables, respectively, allowing extra independent coefficient variables. If $D_B f=\alpha f=0$, where $\alpha=\sum_i X_i^2\varepsilon_i$, then $f=0$.
\end{lemma}
\begin{proof}
With the groups exchanged in \eqref{eq:GJ}, let $G=G^T$ be the nonzero generator of order $R$ and $X$-degree $S$ on all labels, killed by $D_B$. By \eqref{eq:sign} and the Frobenius relation, $D_B\alpha=-\alpha D_B$. Hence $\alpha G$ is killed by $D_B$ and is independent of the $B$-variables. It vanishes by Lemma~\ref{lem:weighted}, since its order $R+1$ would require generators on $S+R+1$ labels.

For each $i$, $\partial_i G$ is killed by $D_B$ by \eqref{eq:sign}. It is nonzero: otherwise $G$ would be supported on $T\setminus\{i\}$, where no generator of order $R$ exists. As $\partial_i G$ has order $R-1$ and $X$-degree $S$, Lemma~\ref{lem:weighted} on $T\setminus\{i\}$ makes it a nonzero constant multiple of the sole generator there. These account for all generators of order $R-1$ on $T$. Thus $f=\sum_i a_i\partial_i G$ with $a_i$ independent of the $X$-variables. By \eqref{eq:sign} and $\alpha G=0$,
\[
0=\alpha f=\Bigl(\sum_i a_i X_i^2\Bigr)G.
\]
Since $G\ne0$, we obtain $\sum_i a_i X_i^2=0$.

For a fixed $i$, the other $N-1\leqslant2(R-1)$ labels can be partitioned into two sets of size at most $R-1$. Choose vectors $u_1,u_2\in K^R$ annihilating the forms in the first and second set, respectively, with $X_i(u_1)=X_i(u_2)=1$. This is possible by the independence assumption. Evaluating the quadratic relation at $u_1+u_2$ and subtracting its values at $u_1$ and $u_2$ gives $2a_i=0$: every other term has one of its two factors zero. Thus all $a_i=0$, and consequently $f=0$.
\end{proof}

\subsection{Coefficient extraction and recovery}
Instead of finding the hyperplane preimage directly, we will find a preimage of a coefficient obtained by mixing $\boldsymbol y$ and $\boldsymbol v$. The following identity explains why this suffices.

For a nonnegative integer $u$ and an array $F$ with coefficients in $K[\boldsymbol x,\boldsymbol y,\boldsymbol v]$, define $\mathcal T_uF:=[z^u]F(\boldsymbol x,\boldsymbol y,\boldsymbol y+z\boldsymbol v)$ componentwise, using a new scalar indeterminate $z$; in the last argument we regard $\boldsymbol y$ as a vector of $K^k$.

To recover the restriction to $\tau=0$, suppose $1\leqslant u<m$ and $3\nmid u$. Suppress the unchanged $\boldsymbol x$-variables and let $G(\boldsymbol y,\boldsymbol v)$ be any polynomial of degrees $(1,m-1)$ in two independent variable vectors in $\ker\tau$. Use a new scalar indeterminate $t$. The following substitution retains the contribution from the first argument and cancels the contribution from the second when we extract a first coefficient. Set $\kappa=1+1/u$ in $K$. Then
\begin{equation}\label{eq:recover}
[t](\mathcal T_uG)(\boldsymbol v+t\boldsymbol y,\boldsymbol v+\kappa t\boldsymbol y)=(-1)^uG(\boldsymbol y,\boldsymbol v).
\end{equation}
Indeed, expand the left as $[z^ut]G(\boldsymbol v+t\boldsymbol y,(1+z)\boldsymbol v+(1+\kappa z)t\boldsymbol y)$. Taking $[t]$ gives
\[
(1+z)^{m-1}G(\boldsymbol y,\boldsymbol v)+(1+\kappa z)(1+z)^{m-2}[t]G(\boldsymbol v,\boldsymbol v+t\boldsymbol y).
\]
Since $(1+z)^m=1+z^m$, the coefficients of $z^u$ in the two scalar factors, for $u<m$, are $(-1)^u$ and $(-1)^u(u+1-\kappa u)=0$, respectively, by the finite geometric series modulo $z^m$. This proves \eqref{eq:recover}. On the hyperplane $\tau(\boldsymbol v)=0$, the defining pairs in $\mathcal M_t$ are $(L_i(\boldsymbol y),L_i(\boldsymbol v))$. A linear mixing of $\boldsymbol y,\boldsymbol v$ with scalar polynomial coefficients preserves their product ideals, as does taking scalar parameter coefficients.

It remains to choose $u$. Besides $1\leqslant u<m$ and $3\nmid u$ for \eqref{eq:recover}, the vanishing argument below will require the largest terminal array order $2m-1-u$ to be at most $\ell$, and the largest excess $\ell-2m+u$ of the $X$-degree over the dimension of the restricted $B$-variables to be nonpositive. Thus we choose $u$ in the interval
\[
2m-1-\ell\leqslant u\leqslant 2m-\ell.
\]
The endpoints are consecutive nonnegative integers, so the interval contains a positive integer not divisible by three. Choose the least such integer $u$, and put $h:=\lfloor u/2\rfloor+1$.
By the choice of $u$ we have
\[
1\leqslant u\leqslant 2m-\ell\leqslant(m-3)/2,
\qquad u<2h\leqslant u+2\leqslant D-u.
\]
Here the bound on $u$ uses its integrality and the oddness of $m$; the last inequality follows from $2u\leqslant m-3$. In particular $2h+1\leqslant m\leqslant k-1$, so the required restrictions and lifts all use at most $k-1$ labels.
The choice $2h>u$ ensures that the highest array still has positive order after a restriction involving $u$ labels.

\subsection{Solving the coefficient equations}
It is therefore enough to find a preimage of $\mathcal T_uF$ in the product ideals. We combine the backward corrections at each restriction level. Restriction to $L_j=0$ can leave equations of too small an order for Lemma~\ref{lem:weighted}. We first construct a sequence of global arrays. A local decomposition, proved using the degree bound of Lemma~\ref{lem:weighted} and Lemma~\ref{lem:terminal}, will then allow us to remove the missing factors while successively discarding the highest arrays.

\begin{lemma}\label{lem:coeff}
If $F\in\mathcal M_2$ has degrees $(1,1,D)$ in $(\boldsymbol x,\boldsymbol y,\boldsymbol v)$ and $\Delta AF=0$, then $\mathcal T_uF=\Delta Q$ for $Q\in\mathcal M_3$ of degrees $(0,D-u+1,u)$.
\end{lemma}
\begin{proof}
\emph{The global equations.} Starting with $F_1=F$, we construct $F_j$ satisfying $\Delta F_j=AF_{j-1}$ for $2\leqslant j\leqslant h$. To match the orders and degrees on the two sides, note that $A$ raises the order by one and the degrees by $(2,1,0)$, whereas $\Delta$ lowers the order by one and raises the degrees by $(1,0,0)$. We therefore seek $F_j\in\mathcal M_{2j}$ of degrees $(j,j,D)$. The condition $\Delta AF_j=0$ holds throughout: it is the hypothesis for $j=1$, and follows from $\Delta AF_j=-A^2F_{j-1}=0$ after each construction.

Use $B=V$, $C=L$. At step $j$, the array $AF_{j-1}$ has at most $j$ missing $B$-factors, by its $C$-degree. We remove it by subtracting $\Delta$-images. If the current remainder $f$ has at most $r$ missing factors and $\Delta f=0$, then each $\rho_J(f)$ for $|J|=r$ is killed by $D_B$. The input order is $2j-1$, and the input degrees in $(X,B,C)=(X,V,L)$ are $(j+1,D,j)$. Applying the degree rule after \eqref{eq:rho} gives order $2j-1-r\geqslant1$ and degrees
\[
(j+1,D-2j+1+r,j-r).
\]
The first two degrees are positive since $2j\leqslant D$, and the label bound for $B=V$ holds. Lemma~\ref{lem:weighted} gives local preimages. Lift and sum them as in \eqref{eq:rho}; the degree rule and the weights $X_iB_i$ of $D_B$ give an array of order $2j$ in $\mathcal M_{2j}$ with degrees $(j,j,D)$. Subtracting its $\Delta$-image preserves $\Delta f=0$ and lowers the missing-factor bound to $r-1$ by \eqref{eq:local}. Repeating down to $r=0$ and adding the lifted corrections gives $F_j$. This completes the construction, also when $h=1$.

\emph{The restricted equations after coefficient extraction.} Put $P_j=\mathcal T_uF_j$. The substitution takes $V_i$ to $L_i+zV_i$, preserving the products of pairs in $\mathcal M_{2j}$; it commutes with $\Delta,A$. Taking the coefficient of $z^u$ leaves degree $u$ in the coordinates of $\boldsymbol v$ and transfers the remaining degree $D-u$ to the coordinates of $\boldsymbol y$. Thus $P_j$ still has order $2j$ and has degrees $(j,D-u+j,u)$, with
\[
\Delta P_j=AP_{j-1}\quad(2\leqslant j\leqslant h),\qquad \Delta AP_h=0.
\]
Now take $B=L$, $C=V$. Each $P_j$ has at most $u$ missing $B$-factors. We decrease the bound $r$ from $u$ to zero. At the start of the step with bound $r$, retain $P_1,\ldots,P_d$, where $d=\lfloor r/2\rfloor+1$. Thus $2d$ is the smallest even integer greater than $r$. We preserve the displayed equations among these arrays, including $\Delta AP_d=0$. Initially $d=h$; the identity $\Delta AP_j=0$ also holds at every lower index by $AP_j=\Delta P_{j+1}$.

At the end of this step we will retain $P_1,\ldots,P_e$, where $e:=\max(1,\lceil r/2\rceil)$. For $r>0$ this is the next step's required length $\lfloor(r-1)/2\rfloor+1$. Fix $J$ with $|J|=r$ and put $M=D-u+r$ and $S'=k-1-r$. The restricted $B$-variables number $S'=3m+1-\ell-r\geqslant m+1$, since $r\leqslant u\leqslant2m-\ell$; there are $\ell+S'$ remaining labels. The operators in \eqref{eq:local} satisfy $D_B\alpha=-\alpha D_B$ by the restricted Frobenius identity. Write $g_j=\rho_J(P_j)$ for $e\leqslant j\leqslant d$. Starting from $D_B\alpha g_d=0$, we extend this sequence to $g_M$, with
\[
D_Bg_{j+1}=\alpha g_j\quad(e\leqslant j<M).
\]
The equations with $j<d$ are already given by the restricted equations. Here $g_j$ has order $2j-r$ and degrees $(j,M-j,u-r)$ in $(X,B,C)$. The initial values have these degrees by \eqref{eq:rho}, and $M\geqslant 2h\geqslant d+1$. If $d\leqslant j<M$ and $D_B\alpha g_j=0$, the array $\alpha g_j$ has order $2j-r+1\geqslant2$ and positive $X$- and $B$-degrees. Lemma~\ref{lem:weighted} thus provides the next $g_{j+1}$ with the stated degrees. This also gives $D_B\alpha g_{j+1}=-\alpha^2g_j=0$.

At the end of this sequence, $\alpha g_M$ is killed by both $D_B$ and $\alpha$. It has $B$-degree zero, order $t_*=2M-r+1=2m-1-2u+r$ between two and $\ell$, and $X$-degree satisfying
\[
M+2-S'=\ell-2m-u+2r\leqslant\ell-2m+u\leqslant0.
\]
If the difference is negative, Lemma~\ref{lem:weighted} with the groups exchanged gives $\alpha g_M=0$. Equality requires $r=u=2m-\ell$, giving $t_*=\ell-1$ and $M+2=S'=m+1\leqslant\ell-1$; Lemma~\ref{lem:terminal} gives the same conclusion.

Set $k_{M+1}=0$. Now work backwards through the sequence. If $g_{j+1}=-D_Bk_{j+2}+\alpha k_{j+1}$, then the equation $D_Bg_{j+1}=\alpha g_j$ gives $\alpha(g_j+D_Bk_{j+1})=0$. This last identity also holds at $j=M$ by the terminal vanishing. Since $2j-r\leqslant2M-r<\ell$, \eqref{eq:alphaexact} gives
\[
g_j=-D_B k_{j+1}+\alpha k_j,
\]
where $k_j$ has order $2j-r-1$ and degrees $(j-2,M-j,u-r)$. Continue to $j=e$. Only $k_e,k_{e+1}$ are needed: the arrays $P_j$ with $j<e$ have order less than $r$. A negative order or degree makes the corresponding correction zero, in particular $k_e=0$ when $2e=r$ or $e=1$.

For every $J$ lift $k_e,k_{e+1}$ by \eqref{eq:rho} and sum their respective lifts, writing $K_i\in\mathcal M_{2i-1}$ for the result and taking all other $K_i=0$. The degree rule gives degrees $(i-2,D-u+i-1,u)$ for $K_i$, and every component index set has size at most $2h+1\leqslant k-1$. For $1\leqslant j\leqslant e$ replace
\[
P_j\ \longleftarrow\ P_j+\Delta K_{j+1}-AK_j.
\]
The local decomposition at $j=e$ and \eqref{eq:local} give $\rho_J(P_e)=0$ for every $J$ of size $r$; those restrictions of all earlier arrays are already zero by their order. Hence the missing-factor bound drops to $r-1$. The equations are preserved: for $2\leqslant j\leqslant e$, both $\Delta P_j$ and $AP_{j-1}$ change by $A\Delta K_j$. For $1\leqslant j\leqslant e$, $\Delta AP_j$ is unchanged since $\Delta A\Delta=\Delta A^2=0$. Discard the arrays with $j>e$. At $r=0$ the sole retained array $P_1$ becomes zero. Since $K_1=0$ throughout, the accumulated changes to $P_1$ are $\Delta$-images of arrays $K_2\in\mathcal M_3$ of degrees $(0,D-u+1,u)$. Their negative sum is the required $Q$.
\end{proof}

\subsection{Returning to the hyperplane}
Let $F^*$ be as in the assertion at the beginning of this section. Lemma~\ref{lem:coeff} gives $\mathcal T_uF^*=\Delta Q$. Restrict $\boldsymbol v$ to $\ker\tau$; this commutes with $\mathcal T_u$ because $\boldsymbol y$ already belongs to $\ker\tau$. Apply \eqref{eq:recover} componentwise. The substitutions and extraction of $[t]$ commute with $\Delta$, which acts only on the $\boldsymbol x$-variables and the array labels. The recovered preimage, including the factor $(-1)^u$, belongs to the product ideals on the two hyperplanes by the observation following \eqref{eq:recover}. It has degrees $(0,1,D)$, since before extracting $[t]$ the total degree in the two hyperplane variables is $D+1$ and every occurrence of $\boldsymbol y$ is accompanied by $t$. This is exactly the assertion used in the division argument above, and completes the proof in characteristic three.

\begin{remark}
Lemma~\ref{lem:terminal} is the characteristic-three equality case of Chen, Huang, Wu and Zhang \cite[Lemma~5.3(2)]{CHWZ}. Lemma~\ref{lem:coeff} gives a direct proof of the characteristic-three case of their Lemma~5.2, using coefficient extraction, restriction and lifting, and simultaneous backward corrections at each restriction level.
\end{remark}

\section{Characteristic two}\label{sec:two}
Now $p=2$, $q=2m$, $k\leqslant m+1$. Besides the initial reduction and the tools in Section~\ref{sec:tools}, this argument uses only Section~\ref{sec:weighted}. For a column or matrix $S$, denote by $S^{[m]}$ the result of raising each entry to the $m$-th power. Set $Z_i:=\boldsymbol v_i^{[m]}$. The coefficient column of $X_i$ is $\boldsymbol w_i^{[m]}$, so $X_i(\boldsymbol x)=(\boldsymbol w_i^{[m]})^{\mathsf T}\boldsymbol x$. Thus any $k$ of the $Z_i$ are independent and $\sum_{i\in\Omega} \boldsymbol w_i^{[m]}Z_i^{\mathsf T}=0$. Identify an array $f$ of order two with the matrix having entry $f_{ij}$ for $i\ne j$ and zero diagonal. In characteristic two this matrix is symmetric. For two columns $\boldsymbol u,\boldsymbol v$ of the same length, the alternating product defined in Section~\ref{sec:tools} has $(i,j)$-coefficient $u_iv_j+v_iu_j$. Accordingly, in matrix formulas we write $\boldsymbol u\wedge\boldsymbol v$ for the matrix $\boldsymbol u\boldsymbol v^{\mathsf T}+\boldsymbol v\boldsymbol u^{\mathsf T}$. If $\boldsymbol u,\boldsymbol v$ are independent constant columns, the map $\boldsymbol z\mapsto(\boldsymbol v^{\mathsf T}\boldsymbol z,\boldsymbol u^{\mathsf T}\boldsymbol z)$ is onto $K^2$, so the column space of $\boldsymbol u\wedge\boldsymbol v$ is their span. The array $H_a$ in \eqref{eq:H} is represented by a symmetric matrix with zero diagonal, independent of $\boldsymbol x$.
\subsection{Polynomial relations on a three-dimensional space}
Fix a subset $D_0\subseteq\Omega$ of size $k-3$ and restrict to the three-dimensional space $U_3:=\bigcap_{a\in D_0}\ker V_a$. Choose a basis of $U_3$ and use coordinate variables $\boldsymbol y:=(y_1,y_2,y_3)^{\mathsf T}$. Let $T_0:=\Omega\setminus D_0$, so $|T_0|=\ell+3=q+5-k$. For $i\in T_0$, write $\ell_i:=V_i|_{U_3}$, with coefficient column $\boldsymbol a_i\in K^3$. Any three of these forms are independent by Section~\ref{sec:tools}. Let $S$ be the $k\times3$ matrix whose columns are the chosen basis of $U_3$, and put $\pi:=(S^{[m]})^{\mathsf T}$. Thus $\pi$ has rank three and $\pi Z_i=\boldsymbol a_i^{[m]}$ for $i\in T_0$.

Let $W$ be the coefficient matrix of the $X_i$ with $i\in T_0$. For $a\in D_0$, restrict the coefficients of $H_a$ to $U_3$; by divisibility only components with both labels in $T_0$ can survive. Define homogeneous polynomial columns of degree $m$ by
\[
Q_{ij}:=Z_i\ell_j^m+Z_j\ell_i^m+\sum_{a\in D_0}Z_a\left.(H_a)_{ij}\right|_{U_3}\qquad(i,j\in T_0).
\]
They satisfy $Q_{ij}=Q_{ji}$ and $Q_{ii}=0$. By \eqref{eq:Frob} and \eqref{eq:H} on $U_3$, comparing coefficients of $\boldsymbol x$ gives
\[
\sum_{i\in T_0}\boldsymbol w_i^{[m]}\ell_i^m=0,\qquad
\sum_{i\in T_0}\boldsymbol w_i^{[m]}\left.(H_a)_{ij}\right|_{U_3}=\boldsymbol w_a^{[m]}\ell_j^m.
\]
Hence $\sum_{i\in T_0}\boldsymbol w_i^{[m]}Q_{ij}^{\mathsf T}=0$ for each $j$: the first and third terms cancel by orthogonality of the two column families, and the second sums to zero.

Put $\boldsymbol r_i:=\boldsymbol a_i^{[m]}$. The three columns of the matrix with rows $\boldsymbol r_i^{\mathsf T}$ form a basis of $\ker W$, by comparing coefficients of $y_1^m,y_2^m,y_3^m$ in the first identity above and using independence of any $\ell$ columns of $W$. Since $W$ is constant, the preceding kernel relation for $Q_{ij}$ can be applied coefficientwise in $\boldsymbol y$. Thus for each fixed $j$, $Q_{ij}$ is a linear function of $\boldsymbol r_i$ with polynomial coefficients: its values on any three distinct labels determine the rest.

For columns $\boldsymbol a,\boldsymbol b\in K^3$, write $\boldsymbol a\times\boldsymbol b:=(a_2b_3-a_3b_2,a_3b_1-a_1b_3,a_1b_2-a_2b_1)^{\mathsf T}$. This product is symmetric in characteristic two. For distinct $i,j\in T_0$, put $\boldsymbol y_{ij}:=\boldsymbol a_i\times\boldsymbol a_j$. These nonzero columns belong to both planes $\ell_i=0$ and $\ell_j=0$, and $\boldsymbol y_{ij}^{[m]}=\boldsymbol r_i\times\boldsymbol r_j$. On the plane $\ell_i=0$, the restricted coefficients $(H_a)_{ih}$ vanish by divisibility, so $Q_{ih}=Z_i\ell_h^m$.

\subsection{Interpolation at plane intersections}
Since $k\leqslant m+1$, we have $|T_0|\geqslant m+4$. Choose $T_1\subseteq T_0$ of size $m+2$. For each unordered pair $\{i,j\}\subseteq T_1$ put
\[
h_{ij}(\boldsymbol y):=\prod_{a\in T_1\setminus\{i,j\}}\frac{\ell_a(\boldsymbol y)}{\ell_a(\boldsymbol y_{ij})}.
\]
By the interpolation basis of Section~\ref{sec:tools}, these polynomials form a basis of the homogeneous degree $m$ space in three variables, with unit evaluation at their own nodes and zero evaluation at the other selected nodes. Set
\[
M(\boldsymbol y):=\sum_{\{i,j\}\subseteq T_1}h_{ij}(\boldsymbol y)Z_i\wedge Z_j.
\]
This is a symmetric matrix with zero diagonal, of size $k\times k$. Set
\[
B(\boldsymbol y):=\begin{pmatrix}0&y_3^m&y_2^m\\y_3^m&0&y_1^m\\y_2^m&y_1^m&0\end{pmatrix}.
\]
We will establish $\pi M\pi^{\mathsf T}=B$ together with the identity
\begin{equation}\label{eq:Qmatrix}
Q_{ih}=M\pi^{\mathsf T}(\boldsymbol r_i\times\boldsymbol r_h)\qquad(i,h\in T_0).
\end{equation}
At a selected node $\boldsymbol y_{ab}$, the matrix $M$ equals $Z_a\wedge Z_b$. Both $\pi M\pi^{\mathsf T}$ and $B$ then equal $\boldsymbol r_a\wedge\boldsymbol r_b$, by the cross product formula. For pairs with first label $a$ we have
\[
M(\boldsymbol y_{ab})\pi^{\mathsf T}(\boldsymbol r_a\times\boldsymbol r_h)
=Z_a\boldsymbol r_b^{\mathsf T}(\boldsymbol r_a\times\boldsymbol r_h)
=Z_a\boldsymbol r_h^{\mathsf T}(\boldsymbol r_a\times\boldsymbol r_b)=Q_{ah}(\boldsymbol y_{ab}).
\]
Here the second equality is the alternating determinant identity in characteristic two, and the last follows from $\ell_a(\boldsymbol y_{ab})=0$. Interchanging $a,b$ gives agreement also for pairs with first label $b$. For each $c\notin\{a,b\}$, the two sides of \eqref{eq:Qmatrix} with $h=c$ agree at $i=a,b,c$ (both vanish at $i=c$). Both sides are linear functions of $\boldsymbol r_i$, so agreement on this basis proves the identity for every $i$. The two identities thus hold at every selected node. Since their entries are homogeneous of degree $m$, the interpolation basis proves both identically.

For $j\in T_1$, the terms in the defining sum of $M$ whose pair does not contain $j$ have a factor $\ell_j$. Hence on $\ell_j=0$ we have $M=Z_j\wedge v$ for a polynomial column $v$.

For $i\notin T_1$ and $j\in T_1$, evaluate at $\boldsymbol y_{ij}$. The matrix there is of the form $Z_j\wedge v$ for a constant column $v$. Choose $h\in T_0\setminus\{i,j\}$. By \eqref{eq:Qmatrix}, its column space contains $Q_{ih}(\boldsymbol y_{ij})=Z_i\ell_h(\boldsymbol y_{ij})^m$, whose scalar factor is nonzero by independence of the three forms. Since $Z_i,Z_j$ are independent, this forces $M(\boldsymbol y_{ij})$ to be a scalar multiple of $Z_i\wedge Z_j$. Since $\pi M\pi^{\mathsf T}=B$ and $B(\boldsymbol y_{ij})=\boldsymbol r_i\wedge\boldsymbol r_j\ne0$, the scalar is one.

Replace any one label of $T_1$ by $i\notin T_1$. At all nodes of the new set, $M$ has the prescribed values $Z_a\wedge Z_b$: they are either original selected values or the values just proved. Interpolation uniqueness therefore gives the same defining sum with this new set. Applying its divisibility property at $i$ shows that on every plane $\ell_i=0$, $M$ is of the form $Z_i\wedge v$ for a polynomial column $v$.

\subsection{The final contradiction}
We shall show that the columns $Z_i$ with $i\in T_1$ belong to a fixed subspace of dimension at most three. For constant rows $r,s\in K^{1\times k}$ put $b(r,s):=rM(\boldsymbol y)s^{\mathsf T}$. This is a symmetric bilinear expression, with $b(r,r)=0$ because $M$ has zero diagonal and the characteristic is two. For four such rows define
\[
F(r_1,r_2,r_3,r_4):=b(r_1,r_2)b(r_3,r_4)+b(r_1,r_3)b(r_2,r_4)+b(r_1,r_4)b(r_2,r_3).
\]
The expression is linear in each row and vanishes when two rows coincide: the term pairing them is zero and the other two terms cancel. Hence it suffices to test $F$ on four distinct members of a row basis.

Choose the row basis dual to $k$ columns $Z_i$ with $i\in T_1$, which is possible since $|T_1|=m+2>k$. For four distinct rows of this basis, $F$ is homogeneous of degree $2m$. On each plane $\ell_h=0$ ($h\in T_0$), we have $M=Z_h\wedge v$ for a polynomial column $v$. Substituting $b(r,s)=(rZ_h)(sv)+(rv)(sZ_h)$ in $F$ gives zero, since each monomial occurs twice. Thus $\ell_h$ divides $F$. If $Z_h$ is one of the other $k-4$ basis columns, all four rows annihilate $Z_h$, so each of the six bilinear factors is divisible by $\ell_h$ and $\ell_h^2$ divides $F$. Since the forms are pairwise nonproportional, their product with those $k-4$ factors counted twice divides $F$. Its degree is $|T_0|+k-4=q+1>2m$, forcing $F=0$ and hence vanishing for all constant rows.

Put $P:=M\pi^{\mathsf T}$ and write $\pi_1,\pi_2,\pi_3$ for the three rows of $\pi$. Since $\pi M\pi^{\mathsf T}=B$, we have $0=F(\pi_1,\pi_2,\pi_3,\lambda)=\lambda P\boldsymbol y^{[m]}$ for every constant row $\lambda$. Hence
\[
P(\boldsymbol y)\boldsymbol y^{[m]}=0.
\]
By Lemma~\ref{lem:monomial}, each row of $P$, regarded as an order-one array of degree $m$ killed by the deletion operator with weights $y_i^m$, has a constant preimage of order two. In characteristic two the images of $e_{\{2,3\}},e_{\{1,3\}},e_{\{1,2\}}$ are the three columns of $B$. Consequently there is a constant $k\times3$ matrix $C$ such that $P=CB$.

At a selected node $\boldsymbol y_{ij}$ we have $P=Z_i\boldsymbol r_j^{\mathsf T}+Z_j\boldsymbol r_i^{\mathsf T}$. Since $\boldsymbol r_i,\boldsymbol r_j$ are independent, the column space there is the span of $Z_i,Z_j$. By $P=CB$, every $Z_i$ with $i\in T_1$ belongs to the column space of $C$, which has dimension at most three. This contradicts the independence of any $k\geqslant4$ of these columns.

\begin{remark}
The characteristic-two argument follows the strategy of Chen, Huang, Wu and Zhang \cite[Section~6]{CHWZ}, but constructs a single homogeneous polynomial matrix directly in three variables rather than first interpolating in two variables and extending one plane at a time. The four-row identity is verified directly above.
\end{remark}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The reduction in Section~\ref{sec:reduction} shows that it suffices to exclude arcs of length $q+2$ and rank $k$ with $4\leqslant k\leqslant q+2-k$. Proposition~\ref{prop:bound} excludes such arcs in characteristic $p\geqslant5$, while Sections~\ref{sec:three} and~\ref{sec:two} exclude them in characteristics three and two, respectively. Together with the constructions in Section~\ref{sec:reduction} attaining the stated bounds, this proves Theorem~\ref{thm:main}.
\end{proof}

\end{document}